\documentclass[11pt]{amsart}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,array}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\newcommand{\R}{\mathbb{R}}
\newcommand{\sech}{\operatorname{sech}}
\newcommand{\artanh}{\operatorname{artanh}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\dv}{\operatorname{div}}

\title{Bounded quadratic systems have at most two limit cycles}

\author{Xulei Sun}
\author{Siyan Li}
\author{Xilin Xia}
\thanks{Xulei Sun: Yale University, \texttt{xulei.sun@yale.edu}.}
\thanks{Siyan Li and Xilin Xia: University of Science and Technology of China.}

\date{\today}

\begin{document}

\begin{abstract}
A planar quadratic system is called bounded if every positive semi-orbit is bounded.
Perko conjectured that a bounded quadratic system has at most two limit cycles.
We prove this conjecture. Since bounded quadratic systems with two limit cycles
are known, the bound is sharp. By results of Dickson--Perko and
Coll--Gasull--Llibre it suffices to treat systems with three finite
equilibria. For these systems the line $y=d$ in the Dickson--Perko normal form
is either invariant or crossed in one direction only, every limit cycle
surrounds exactly one of the two antisaddles, and on each side of the line the
system becomes a Li\'enard-type equation. We then split the parameter space
into twelve cases defined by explicit sign and order conditions. In eleven
cases each nest of limit cycles contains at most one cycle. In the remaining
case one nest is empty and the other contains at most two cycles; the proof of
this bound uses the half-orbit comparison method of Cao, Chen and Tang.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

A planar quadratic system is a system
\[
\dot x=P(x,y),\qquad \dot y=Q(x,y)
\]
where $P$ and $Q$ are real polynomials of degree at most two and at least one of
them has degree two. Following Dickson and Perko~\cite{DP}, we call the system
\emph{bounded} if every positive semi-orbit exists for all $t\ge0$ and is
bounded. The bound may depend on the orbit. A \emph{limit cycle} is an isolated
nonconstant periodic orbit. Throughout the paper limit cycles are counted as
geometric curves: two limit cycles are different if they are different subsets
of the plane.

Dickson and Perko classified bounded quadratic systems~\cite{DP}. When the set
of finite equilibria of such a system is finite, it contains at most three
points. Coll, Gasull and Llibre~\cite[Theorem~C(i)]{CGL} proved that a bounded
quadratic system with one or two finite equilibria has at most one limit cycle.
Their Proposition~C5 bounds the order of a weak focus of a bounded quadratic
system by two; see also~\cite[Theorem~2.8]{DHP} for the corresponding bound on
small-amplitude limit cycles. Li, Llibre and Zhang~\cite[Theorem~C]{LLZ} showed
that at most two limit cycles appear when a bounded quadratic system with a
center is perturbed within the class of bounded quadratic systems. Bounded quadratic systems
with two limit cycles exist, both with one cycle around each of the two
antisaddles and with two cycles around the same antisaddle; see~\cite[\S4.14, Corollaries~1
and~2]{Perko} and~\cite{LLZ}. Based on these results Perko
conjectured~\cite[\S4.14, p.~488]{Perko} that every bounded quadratic system has
at most two limit cycles. A survey of bounded quadratic systems and their local
bifurcations is given in~\cite{DHP}.

We prove the conjecture.

\begin{theorem}\label{thm:main}
Every bounded quadratic system has at most two limit cycles.
\end{theorem}

Together with the examples quoted above, Theorem~\ref{thm:main} shows that two
is the maximal number of limit cycles of a bounded quadratic system.

\subsection*{Outline of the proof}
By the Dickson--Perko normal forms and the theorem of Coll, Gasull and Llibre,
it suffices to consider the systems
\begin{equation}\label{eq:intro-system}
\dot x=-qx+by+y^2,\qquad \dot y=(d-y)x+ey+cy^2,\qquad q>0,\quad |c|<2,
\end{equation}
with three distinct finite equilibria. Section~\ref{sec:reduction} carries out
this reduction. The equilibria lie at three heights $0<S<B$; the middle one is a
saddle and the other two are antisaddles. On the line $y=d$ the vertical
velocity is the constant $dE$, where $E=e+cd$. Hence the line is invariant or
is crossed in one direction only, and every periodic orbit lies on one side of
it. On each side, the coordinates $u=\log|y-d|$ and $v=\dot y/(y-d)$ turn the
system into an equation of the form
\[
\dot u=v,\qquad \dot v=-g(u)+\beta(u)v.
\]
We also show that every periodic orbit surrounds exactly one antisaddle, and that
its range of heights avoids the heights of the other two equilibria. We call the
family of periodic orbits surrounding a given antisaddle, isolated or not, a
\emph{nest}. There are at most two nests.

The parameters are then divided into twelve cases by explicit sign and order
conditions on the coefficients (Section~\ref{sec:cases}). In each case we bound
the number of cycles in each nest by one of the following tools:
\begin{itemize}
\item a Dulac function or an energy function (Lemma~\ref{lem:dulac});
\item a uniqueness lemma for Li\'enard equations whose damping has one simple
  root, related to a lemma of Zhao and Zhang~\cite{ZZ}
  (Lemma~\ref{lem:oneroot});
\item a uniqueness lemma of the type introduced by Zhang Zhifen~\cite{Zhang58,Zhang86},
  in a variant with strict derivative conditions of the form used by
  Coppel~\cite[Theorem~2]{Coppel88} (Lemma~\ref{lem:zhang});
\item a comparison of the two halves of an orbit at equal potential, which
  excludes cycles when the trace at the upper antisaddle is not positive
  (Proposition~\ref{prop:nonpos-trace});
\item two theorems on a normalized Li\'enard equation (Theorems~\ref{thm:W1}
  and~\ref{thm:W2}), which give at most one and at most two cycles,
  respectively.
\end{itemize}
In eleven of the twelve cases every nest contains at most one cycle. In the
remaining case the nest on the far side of the line $y=d$ is empty, and the nest
on the side of the saddle contains at most two cycles by Theorem~\ref{thm:W2}.
Since every cycle belongs to exactly one nest, the total number is at most two.

Theorems~\ref{thm:W1} and~\ref{thm:W2} are proved in
Sections~\ref{sec:halforbits} and~\ref{sec:standard} with the method of Cao,
Chen and Tang~\cite{CCT}. A periodic orbit of a Li\'enard system is cut along the
vertical axis into two half-orbits. Each half-orbit is described by its
half-width and the relative midpoint of its endpoints, and it is compared with an
arc of a model system whose Li\'enard primitive, written as a function of the
potential, is a quadratic polynomial. For a matched pair of half-orbits the
endpoint data determine the return multiplier. We use the quadratic fit of
\cite[\S\S2--4]{CCT} and give complete proofs of the facts we need. Our
criterion for two cycles, Proposition~\ref{prop:cond-curv}, uses the sign of the
derivative of the left curvature only where this curvature is nonnegative; the
left branch need not be convex (Remark~\ref{rem:nonconvex}).

For Lemmas~\ref{lem:oneroot} and~\ref{lem:zhang} we give complete proofs as
well. We do not rely on the hyperbolicity statements that are sometimes attached
to Zhang's theorem in the literature, and Lemma~\ref{lem:oneroot} is proved
without reference to~\cite{ZZ}.

\subsection*{Use of computer algebra}
Many steps of the proof come down to identities between explicit rational
functions, to factorizations, and to sign statements for explicit polynomials
on explicit sets. Each of these is stated in the text together with the reason
it holds. We also checked these algebraic steps with a script that uses exact
rational arithmetic in SymPy; no numerical approximation and no decision
procedure is used. The analytic hypotheses and the limiting arguments are given
in the text and are not part of the script. Appendix~\ref{app:checks} lists what
the script checks.
The script also enumerates all orderings of the quantities that define the
twelve cases and confirms that every ordering falls into exactly one case.

\subsection*{Formal verification}
Theorem~\ref{thm:main}, Theorems~\ref{thm:W1} and~\ref{thm:W2}, and the
existence of a bounded quadratic system with exactly two limit cycles have been
formalized in the proof assistant Lean~4 (version 4.36.0) with the Mathlib
library. In the formal statement a limit cycle is a nonconstant periodic orbit
that has an open neighbourhood containing no other periodic orbit, and limit
cycles are counted as subsets of the plane. The formalization does not assume
the results of Dickson--Perko and Coll--Gasull--Llibre; it proves the parts of
them that are used. The four main statements depend only on the standard axioms
of Lean (propositional extensionality, choice and quotient soundness). They were
checked by the Lean kernel, by a complete replay of all declarations including
Mathlib, and by the independent type checker \texttt{nanoda}. Several
intermediate lemmas are formalized in the special form needed for the proof or
by a different argument, and the statement at the end of
Section~\ref{sec:cases} about all periodic orbits is not formalized. The Lean
source files are distributed together with this paper.

\subsection*{Notation}
Dots denote derivatives with respect to the time $t$ of the system under
discussion. A prime denotes the derivative with respect to the variable named
in the text; when a lemma uses a prime in a different sense, this is stated in
the lemma. Symbols introduced in a section are local to that section unless
stated otherwise.

\section{Reduction to three equilibria and the line \texorpdfstring{$y=d$}{y=d}}\label{sec:reduction}

\subsection{Reduction}

A quadratic system without finite equilibria has no periodic orbits, since a
periodic orbit surrounds equilibria of total index one. Otherwise we move one
equilibrium to the origin. We use the normal forms of Dickson and Perko
\cite[Theorem~1 and Lemmas~2--4]{DP}: after a linear change of coordinates and a
multiplication of time by a positive constant, a bounded quadratic system with an
equilibrium at the origin is linear or has one of the following three forms, and
the listed inequalities hold.
\begin{enumerate}
\item[(I)] $(px,\ dx+ey+xy)$ with $p<0$, $e\le0$;
\item[(II)] $(px+by+y^2,\ ey)$ with $p,e\le0$ and $p+e<0$;
\item[(III)] $(px+by+y^2,\ (d-y)x+ey+cy^2)$ with $|c|<2$, and either $p<0$, or
  $p=d=0$, or $p=0$, $d\ne0$, $b=-d$, $e+cd\le0$.
\end{enumerate}

In form (I) the line $x=0$ is invariant and $\dot x=px$ has constant sign on
each side of it, so a periodic orbit would have to lie on $x=0$; but the
restriction to this line is a scalar equation without periodic orbits. In form
(II) we have $\dot y=ey$. If $e\ne0$ the same argument applies with the line
$y=0$, and if $e=0$ every horizontal line is invariant and carries a scalar flow.
Periodic orbits of linear systems belong to continuous families around a center,
so they are not isolated.

If $P$ and $Q$ have a common factor, a periodic orbit $\Gamma$ does not meet the
zero set of that factor (which consists of equilibria). Near $\Gamma$ we may divide
the field by the factor, which is a change of time, and obtain a field of degree
at most one. Hence $\Gamma$ is not isolated. In form (III) with $p=d=0$ the common
factor is $y$. In the last case of (III) the first component is $y(y-d)$, and the
second component equals $dx$ on $y=0$ and $d(e+cd)$ on $y=d$. So either $y-d$ is
a common factor, or the origin is the only equilibrium.

Coll, Gasull and Llibre proved \cite[Theorem~C(i)]{CGL} that a bounded quadratic
system with one or two distinct finite equilibria has at most one limit cycle.
Therefore Theorem~\ref{thm:main} follows from the case of form (III) with $p<0$
and three distinct finite equilibria. We write $q=-p>0$ and consider
\begin{equation}\label{eq:PQ}
P=-qx+by+y^2,\qquad Q=(d-y)x+ey+cy^2,\qquad q>0,\quad |c|<2 .
\end{equation}

On $P=0$ we have $x=y(b+y)/q$. Substituting this into $Q$ gives
\begin{equation}\label{eq:cubic}
-qQ\bigl(y(b+y)/q,\,y\bigr)=y\,(y^2+Ly+D),\qquad L=b-d-qc,\quad D=-qe-db .
\end{equation}
Each real root of this cubic gives exactly one equilibrium. A translation that
moves an equilibrium to the origin keeps the form~\eqref{eq:PQ} and does not
change $q$ and $c$; it changes $b,d,e$. We translate the lowest of the three
equilibria to the origin. Then the three equilibria lie at heights $0<S<B$, so
\[
y^2+Ly+D=(y-S)(y-B).
\]

\medskip
\noindent\textbf{Standing assumptions.} From now on the system is
\eqref{eq:PQ} with $q>0$, $|c|<2$, and with equilibria at heights $0<S<B$.
We put
\[
E=e+cd .
\]
Dividing \eqref{eq:cubic} by $y$ and evaluating at $y=d$ gives
\begin{equation}\label{eq:qE}
qE=(d-S)(B-d).
\end{equation}

\subsection{The line \texorpdfstring{$y=d$}{y=d} and the nests}

On the line $y=d$ we have $\dot y=Q(x,d)=dE$ for every $x$. So the line is
invariant if $dE=0$. If $dE\ne0$, every intersection of an orbit with the line
is transversal and has the direction given by the sign of $dE$.

For an equilibrium $(x_0,y_0)$ let $J$ be the Jacobian matrix of $(P,Q)$. Since
$P_x=-q$, differentiating \eqref{eq:cubic} along the curve $P=0$ shows that
$\det J=\varphi'(y_0)$, where $\varphi(y)=y(y-S)(y-B)$. Hence the determinants at
the equilibria of heights $0$, $S$, $B$ are positive, negative and positive. The
equilibrium at height $S$ is a saddle and the other two are antisaddles, that
is, equilibria with positive Jacobian determinant.

\begin{lemma}\label{lem:geometry}
Let $\Gamma$ be a periodic orbit of \eqref{eq:PQ} and let $D_\Gamma$ be the
bounded component of $\R^2\setminus\Gamma$.
\begin{enumerate}
\item $\Gamma\cup D_\Gamma$ lies in one of the open half-planes $y>d$ and $y<d$.
\item $D_\Gamma$ contains exactly one equilibrium, and it is an antisaddle.
  Two periodic orbits around the same antisaddle are nested.
\item Let $[y_-,y_+]$ be the set of heights of points of $\Gamma$. The heights of
  the two equilibria outside $D_\Gamma$ do not lie in $[y_-,y_+]$.
\item Let $(x_0,y_0)$ be the equilibrium in $D_\Gamma$. Then $\Gamma$ meets the
  half-line $\{y=y_0,\ x<x_0\}$ in exactly one point, and the crossing is
  transversal.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) If $dE=0$, the line $y=d$ is invariant and cannot meet $\Gamma$. If $dE\ne0$,
all crossings of the line go in the same direction, so a closed orbit cannot
cross it. In both cases $\Gamma$ lies in one open half-plane. The line is
connected and unbounded, so if it met $D_\Gamma$ it would also meet $\Gamma$.

(2) The sum of the indices of the equilibria in $D_\Gamma$ is one. We show that
the saddle is not in $D_\Gamma$. A saddle has a real eigenvector $w$. On the line
through the saddle in direction $w$, the component of the field normal to the
line is a polynomial of degree at most two in the arclength parameter $\sigma$
measured from the saddle. Its constant term vanishes because the saddle is an
equilibrium, and its linear term vanishes because $Jw$ is parallel to $w$. So the
normal component is $\kappa\sigma^2$ for some constant $\kappa$. If $\kappa\ne0$,
all crossings of the line away from the saddle have the same direction; if
$\kappa=0$, the line is invariant. In either case a periodic orbit cannot meet
the line: in the first case it would have to cross back in the opposite
direction. But a periodic orbit surrounding the saddle meets every line through
the saddle. So $D_\Gamma$ contains antisaddles only, and since the index sum is
one it contains exactly one. Two periodic orbits are disjoint Jordan curves, and
if they surround the same point they are nested.

(3) and (4). Let $y_1$ be a height with $y_1\ne d$. On the horizontal line
$y=y_1$ the function $Q$ is a nonconstant affine function of $x$, so it vanishes
at exactly one point $x^*$. If $(x^*,y_1)\notin\Gamma$, every point of
$\Gamma$ on this line is a transversal crossing. Along the line, consecutive
crossings of a Jordan curve traversed by a flow alternate in direction, so the
sign of $Q$ alternates along the crossing points. Since $Q$ changes sign only at
$x^*$, there are at most two crossings, one on each side of $x^*$. If
$y_-<y_1<y_+$, there are at least two crossings, hence exactly two, and the point
$(x^*,y_1)$ between them lies in $D_\Gamma$.

Now let $y_1$ be the height of an equilibrium. If $y_1=d$, then $y_1\notin
[y_-,y_+]$ by (1). If $y_1\ne d$, then $(x^*,y_1)$ is this equilibrium, which is
not on $\Gamma$. The height $y_1$ is not $y_-$ or $y_+$,
since at a point of $\Gamma$ of extremal height we have $Q=0$. If $y_-<y_1<y_+$,
the previous paragraph shows that the equilibrium lies in $D_\Gamma$. This proves
(3). Applied to the equilibrium in $D_\Gamma$, the same argument shows that
$\Gamma$ crosses the line $y=y_0$ exactly once on each side of $x_0$, which
gives (4).
\end{proof}

The family of periodic orbits surrounding a given antisaddle, isolated or not,
is called a \emph{nest}. By Lemma~\ref{lem:geometry} there are at most two nests, every
periodic orbit belongs to exactly one nest, and all orbits of a nest cross the
same half-line transversally, once each.

\subsection{Li\'enard form on each side of the line}

On each open half-plane $\pm(y-d)>0$ put
\begin{equation}\label{eq:uv}
u=\log|y-d|,\qquad v=\frac{Q}{y-d}.
\end{equation}
Since $\partial v/\partial x=-1$, the map $(x,y)\mapsto(u,v)$ is a diffeomorphism
of the half-plane onto $\R^2$. Dividing $Q$ by $y-d$ gives
$v=-x+e+2cd+c(y-d)+dE/(y-d)$, and a direct computation using \eqref{eq:cubic}
gives
\begin{equation}\label{eq:G}
\dot u=v,\qquad \dot v=-g+\beta v,\qquad
g=\frac{y(y-S)(y-B)}{y-d},\qquad
\beta=c(y-d)-q-\frac{dE}{y-d},
\end{equation}
where $y=d\pm e^u$. Here $g$ and $\beta$ depend on $u$ only.

Let the antisaddle at height $y_0$ be surrounded by some periodic orbit; then
$y_0\ne d$ by Lemma~\ref{lem:geometry}(1). Let $J_y$ be the connected component
containing $y_0$ of the set obtained from $\R$ by removing $d$ and the heights of
the other two equilibria. By Lemma~\ref{lem:geometry}, the set of heights of each
orbit of the nest is a compact subset of $J_y$. In the coordinates
\eqref{eq:uv}, $J_y$ corresponds to an open interval $J$ of values of $u$, and
all orbits of the nest lie in $J\times\R$. We call $J\times\R$ the \emph{strip
of the nest}. In this strip, $g$ vanishes only at the
point $u_0$ corresponding to the height $y_0$. The Jacobian determinant of the
field $(v,-g+\beta v)$ at $(u_0,0)$ is $g'(u_0)$, and it is positive because
the equilibrium is an antisaddle. Hence $g<0$ for $u<u_0$ and $g>0$ for $u>u_0$
in the strip.

\section{Three uniqueness lemmas for Li\'enard equations}\label{sec:tools}

In this section we consider equations of the form
\begin{equation}\label{eq:lienard-u}
\dot u=v,\qquad \dot v=-g(u)+\beta(u)v,\qquad (u,v)\in I\times\R,
\end{equation}
where $I$ is an open interval, and related systems. We call $g$ the restoring
force and $\beta$ the gain. Replacing $(t,v)$ by $(-t,-v)$ changes $\beta$ into
$-\beta$ and keeps $g$; it maps periodic orbits to periodic orbits.

\subsection{Dulac functions}

\begin{lemma}\label{lem:dulac}
Let $g,\beta\in C^1(I)$ and let $J\in C^1(I)$. Put
\begin{equation}\label{eq:dulac}
\rho=\exp\Bigl(-J(u)v+\int^u J\beta\,du\Bigr),\qquad
\frac{\dv(\rho X)}{\rho}=\beta+Jg-J'v^2,
\end{equation}
where $X$ is the vector field \eqref{eq:lienard-u}. If
$\beta+Jg-J'v^2$ has constant sign on $I\times\R$ and does not vanish
identically on any nonempty open set, then \eqref{eq:lienard-u} has no periodic
orbit in $I\times\R$. In particular this holds with $J=0$ if $\beta$ has constant
sign on $I$ and does not vanish identically on any open subinterval.
\end{lemma}

\begin{proof}
The formula for $\dv(\rho X)/\rho$ follows by differentiating $\log\rho$. If
$\Gamma$ were a periodic orbit bounding the open disc $D_\Gamma$, the flux of
$\rho X$ through $\Gamma$ would be zero, while by Green's formula it equals the
integral of $\dv(\rho X)$ over $D_\Gamma$, which is nonzero.
\end{proof}

\subsection{Damping with one simple root}

The next lemma is close to Lemma~2 of Zhao and Zhang~\cite{ZZ}. We give a
complete proof.

\begin{lemma}\label{lem:oneroot}
In \eqref{eq:lienard-u}, let $z=z(u)$ be a $C^1$ function with $dz/du>0$ which
maps $I$ onto $(z_{\min},\infty)$, and let $z_f\in(z_{\min},\infty)$. Assume
that for some $\epsilon\in\{1,-1\}$ and some real $\zeta$
\[
\epsilon\beta=C(z)(z-\zeta),\qquad g=C(z)W(z)(z-z_f),\qquad C>0,\quad W>0,\quad W_z>0
\]
on $(z_{\min},\infty)$, with $C,W\in C^1$. Then \eqref{eq:lienard-u} has at most
one periodic orbit in $I\times\R$.
\end{lemma}

\begin{proof}
By the remark at the start of the section we may assume that
$\beta=C(z)(z-\zeta)$. Write $z'=dz/du>0$.

If $\zeta\le z_{\min}$, then $\beta>0$ on $I$ and Lemma~\ref{lem:dulac} with
$J=0$ excludes periodic orbits.

If $\zeta\ge z_f$, take $J=-1/W$ in \eqref{eq:dulac}. Then
\[
\beta+Jg-J'v^2=C(z)(z_f-\zeta)-J'v^2,\qquad J'=\frac{W_zz'}{W^2}>0,
\]
which is $\le0$ and is negative wherever $v\ne0$. Lemma~\ref{lem:dulac} excludes
periodic orbits, also when $\zeta=z_f$.

It remains to treat $z_{\min}<\zeta<z_f$. Let $u_f=z^{-1}(z_f)$, and put
$x=u-u_f$ and $x_0=z^{-1}(\zeta)-u_f<0$. Reversing time and replacing $v$ by
$-v$ we obtain
\[
\dot x=v,\qquad \dot v=-g-fv,\qquad f=C(z)(z-\zeta).
\]
Now $xg>0$ for $x\ne0$, $f<0$ for $x<x_0$ and $f>0$ for $x>x_0$. For $x\ne x_0$
put
\[
h=\frac gf=W(z)\,\frac{z-z_f}{z-\zeta}.
\]
On the two outer regions $x<x_0$ and $x>0$,
\[
h_z=W_z\,\frac{z-z_f}{z-\zeta}+\frac{W(z)(z_f-\zeta)}{(z-\zeta)^2}>0 .
\]
Hence $H=h_x/f$ is negative for $x<x_0$ and positive for $x>0$. Apart from the
sign of $h$, which follows from the signs of $g$ and $f$, this is the only
property of $h$ that we use.

Let $\Gamma$ be a periodic orbit. The only equilibrium in the strip is $(0,0)$,
since an equilibrium needs $v=g=0$. The orbit $\Gamma$ has index one, so its
interior contains $(0,0)$. Each of the two vertical half-lines
$\{x=0,\ v>0\}$ and $\{x=0,\ v<0\}$ runs from $(0,0)$ to infinity, so it meets
$\Gamma$. All intersections are transversal because $\dot x=v\ne0$ there, and
the sign of $\dot x$ is constant on each half-line. At consecutive crossing
points along a half-line, a Jordan curve traversed by a flow crosses in
opposite directions. Since all crossings of one half-line have the same
direction, each half-line meets $\Gamma$ exactly once, and $\Gamma$ is
traversed clockwise.
On the part of $\Gamma$ in $x>0$, every point with $v=0$ is a strict local
maximum of $x$ because $\dot v=-g<0$ there; on the part in $x<0$, every such
point is a strict local minimum. Hence $\Gamma$ has exactly two turning points,
with abscissae $l<0<r$. The energy $v^2/2+\int g\,dx$ has derivative $-fv^2$, so
$\oint fv^2\,dt=0$. If $l\ge x_0$, then $f\ge0$ on $[l,r]$ and $f>0$ on an
interval, which is impossible. So $l<x_0$.

On $l<x<r$ write the two branches of $\Gamma$ as $v=p(x)>0$ and $v=-n(x)<0$, and
put
\[
A=p+n,\qquad \tau=\frac{p^2-n^2}{2},\qquad \Delta=pn .
\]
From $p_x=-f-g/p$ and $n_x=f-g/n$ we get
\[
A_x=-\frac{gA}{\Delta},\qquad \tau_x=-fA .
\]
Thus $\tau$ increases on $(l,x_0)$ and decreases on $(x_0,r)$, and $\tau=0$ at
$l$ and at $r$. Let $\tau_*=\tau(x_0)>0$. For $0<\tau<\tau_*$ let
$x_L(\tau)\in(l,x_0)$ and $x_R(\tau)\in(x_0,r)$ be the two points with this
value of $\tau$, and let $A_L,A_R$, $h_L,h_R$, $H_L,H_R$ be the values of
$A,h,H$ at these points. Since $p-n=2\tau/A$,
\[
\Delta=\frac{A^2}{4}-\frac{\tau^2}{A^2},\qquad
\frac{dA}{d\tau}=\frac h\Delta,\qquad \frac{dh}{d\tau}=-\frac HA
\]
on each branch. For fixed $\tau$, $\Delta$ is strictly increasing in $A$.

At $x_0$ both speeds $p,n$ are nonzero, so $A(x_0),\Delta(x_0)>0$. Since
$f'(x_0)=C(\zeta)z'(u_f+x_0)>0$, the relation $\tau_x=-fA$ gives
\[
\tau_*-\tau(x)=\tfrac12f'(x_0)A(x_0)(x-x_0)^2+o\bigl((x-x_0)^2\bigr).
\]
So on both branches $dA/d\tau=g/(f\Delta)=O((\tau_*-\tau)^{-1/2})$, which is
integrable up to $\tau_*$, and $A_L$, $A_R$ tend to the same limit $A(x_0)$. Put
$\tau_c=\tau(0)$. For $\tau_c<\tau<\tau_*$ we have $x_R\in(x_0,0)$, where $g<0<f$,
and $x_L<x_0$, where $g<0$ and $f<0$; hence $h_L>0>h_R$. Integrating
$d(A_L-A_R)/d\tau>0$ up to $\tau_*$ gives $A_R>A_L$ on $[\tau_c,\tau_*)$.

Suppose that $A_R<A_L$ on some interval, and let $(a,b)$ be a maximal such
interval. Then $0\le a<b<\tau_c$. If $a>0$, the difference $A_R-A_L$ is zero at
$a$ and negative after $a$; since $\Delta$ depends only on $A$ and $\tau$, this
gives $h_R(a)\le h_L(a)$. The same inequality holds if $a=0$. Indeed, at a
turning point $X\in\{l,r\}$ we have $\ddot x=-g(X)\ne0$, so with
$\delta=|x-X|$ we have $p,n\sim\sqrt{2|g(X)|\delta}$, and integrating
$\tau_x=-fA$ gives $A^3/\tau\to12h(X)$ as $\tau\to0$. On $(a,b)$ we have
$x_R>0$ and $x_L<x_0$, so
\[
\frac{d(h_R-h_L)}{d\tau}=-\frac{H_R}{A_R}+\frac{H_L}{A_L}<0 .
\]
Hence $h_R(b)<h_L(b)$. At $b$ the two widths are equal, so the derivative of
$A_R-A_L$ at $b$ is $(h_R-h_L)/\Delta<0$. On the other hand $A_R-A_L<0$ on
$(a,b)$ and $A_R-A_L=0$ at $b$, so this derivative is nonnegative, a
contradiction. Therefore $A_R\ge A_L$ on $(0,\tau_*)$, with
strict inequality on $[\tau_c,\tau_*)$.

The integral of the damping along $\Gamma$ is
\[
I=\oint_\Gamma f\,dt=\int_l^r\frac{fA}{\Delta}\,dx
=\int_0^{\tau_*}\Bigl(\frac1{\Delta_R}-\frac1{\Delta_L}\Bigr)d\tau<0 .
\]
Near the turning points $\Delta\asymp\tau^{2/3}$, and at all other endpoints the
speeds are nonzero, so these integrals converge. The divergence of the field is
$-f$, so the multiplier of $\Gamma$ is $\exp(-I)>1$. Thus every periodic orbit of
the reversed system is hyperbolic and repelling.

Suppose there are two periodic orbits. The closed annulus between them contains
no equilibrium. By the Poincar\'e--Bendixson theorem the positive orbit of each
of its points has a periodic orbit as $\omega$-limit set, so it returns to the
half-line $\{x=0,\ v>0\}$. The return map on the segment of this half-line
between the two orbits is continuous and increasing. Its fixed points are the
periodic orbits, and at each of them the return map has derivative $>1$. The
fixed points are isolated, hence finite in number, and at each of them the
displacement changes sign from negative to positive. Two consecutive zeros of a
continuous function cannot both be crossings from negative to positive. This
contradiction proves the lemma.
\end{proof}

\subsection{Zhang's lemma with an increasing velocity function}

The following lemma is a version of the uniqueness theorem of Zhang
Zhifen~\cite{Zhang58,Zhang86}. Coppel~\cite[Theorem~2]{Coppel88} states a
theorem of this type with the conclusion that there is at most one periodic orbit
and that it is stable if it exists. Our lemma assumes a strict sign of the
derivative of $f/g_1$, which is stronger than the monotonicity assumed by Coppel,
and it also excludes a neutral cycle. We include a proof.

\begin{lemma}\label{lem:zhang}
Let $w_*$ lie in an open interval $I$, and consider on $I\times\R$ the system
\begin{equation}\label{eq:zhang}
\frac{dw}{d\tau}=U:=\psi(V)-F(w),\qquad \frac{dV}{d\tau}=-g_1(w),
\end{equation}
with $f=F'$. Assume $f,g_1\in C^1(I)$, $\psi\in C^1(\R)$, $\psi'>0$, and, for
$w\ne w_*$,
\begin{equation}\label{eq:zhang-hyp}
(w-w_*)g_1(w)>0,\qquad f(w_*)\,\bigl(f/g_1\bigr)'(w)<0 .
\end{equation}
Then \eqref{eq:zhang} has at most one nonconstant periodic orbit in $I\times\R$.
If it exists, it is attracting when $f(w_*)<0$ and repelling when $f(w_*)>0$,
and its multiplier is not equal to one.
\end{lemma}

\begin{proof}
Reversing time and putting $\widehat V=-V$ replaces $(\psi,F,g_1)$ by
$(-\psi(-\widehat V),-F,g_1)$. This keeps both strict inequalities
\eqref{eq:zhang-hyp} and $\psi'>0$, and the return maps are replaced by their
inverses. So we may assume $f(w_*)<0$. Then $m=f/g_1$ satisfies $m'>0$ on both
sides of $w_*$, and $m(w_*^-)=+\infty$, $m(w_*^+)=-\infty$.

\emph{A common section and the innermost cycle.} Let $\Gamma$ be a periodic
orbit. Since $\oint g_1\,d\tau=0$, it meets both sides of $w=w_*$. On the line
$w=w_*$ we have $g_1=0$, so every intersection of $\Gamma$ with this line that is
not an equilibrium is transversal, and both directions of crossing occur.
Hence the equation $\psi(V_e)=F(w_*)$ has a solution, which is unique because
$\psi$ is increasing; we do not need $\psi$ to be onto. The point $(w_*,V_e)$ is
the only equilibrium. The upper half-line $\Sigma=\{w=w_*,\ V>V_e\}$ is crossed
only to the right and the lower half-line only to the left. Crossings of a
Jordan curve along a half-line alternate, so $\Gamma$ meets each half-line
exactly once, the equilibrium lies inside $\Gamma$, and periodic orbits are
nested. Where $U=0$ we have $d^2w/d\tau^2=-\psi'(V)g_1(w)$, which is negative for
$w>w_*$ and positive for $w<w_*$. So each periodic orbit runs clockwise, has
exactly one leftmost point $w_-<w_*$ and one rightmost point $w_+>w_*$, and
consists of an upper arc with $U>0$ and a lower arc with $U<0$, both graphs over
$(w_-,w_+)$.

Fix a periodic orbit as an outer boundary. Inside it the only equilibrium is
$(w_*,V_e)$. Put
\[
\mathcal H=\int_{w_*}^w g_1(r)\,dr+\int_{V_e}^V\bigl[\psi(\nu)-F(w_*)\bigr]d\nu,
\qquad
\frac{d\mathcal H}{d\tau}=-g_1(w)\bigl[F(w)-F(w_*)\bigr].
\]
The function $\mathcal H$ is positive definite near the equilibrium. In a small
sublevel disc, $d\mathcal H/d\tau\ge0$, with strict inequality for $w\ne w_*$,
and an orbit other than the equilibrium cannot stay on the line $w=w_*$ for a
time interval. Hence orbits cannot enter small sublevel discs, even if
$g_1'(w_*)=0$. Every orbit inside the outer cycle other than the equilibrium
stays, in forward time, in the closed disc bounded by the outer cycle and
outside some small sublevel disc. By the Poincar\'e--Bendixson theorem its
$\omega$-limit set is a periodic orbit, which crosses $\Sigma$; so the orbit
returns to $\Sigma$. Let $\Pi(s)$ be the return map, where $s=V$ is the height on
$\Sigma$; it is $C^1$. For $s$ close to $V_e$ we have $\Pi(s)>s$: while the orbit
stays in a small disc, $\mathcal H$ increases strictly, once it leaves the disc it
cannot come back, and $\mathcal H$ is increasing along $\Sigma$. Let $s_C$ be the
smallest fixed point between such an $s$ and the height of the outer cycle, and
let $C$ be the corresponding periodic orbit, the \emph{innermost} cycle. The
displacement is positive to the left of $s_C$, so $\Pi'(s_C)\le1$. The divergence
of \eqref{eq:zhang} is $-f$, so
\[
\Pi'(s_C)=\exp(-I_C),\qquad I_C=\oint_C f\,d\tau\ge0 .
\]

\emph{Two cuts.} For every periodic orbit with $I_C\ge0$ we have
$m(w_-)<m(w_+)$. Otherwise choose $\lambda$ with $m(w_+)\le\lambda\le m(w_-)$.
By the monotonicity of $m$ on each side and the sign of $g_1$, the function
$f_\lambda=f-\lambda g_1$ is $\le0$ on $[w_-,w_+]$ and $f_\lambda(w_*)<0$. Since
$\oint g_1\,d\tau=0$, this contradicts $\oint_C f_\lambda\,d\tau=I_C\ge0$.

Now choose $m(w_-)<\lambda<m(w_+)$. By the limits of $m$ at $w_*$ there are
unique points $w_-<l<w_*<r<w_+$ with $m(l)=m(r)=\lambda$, and $f_\lambda<0$ on
$(l,r)$. Along orbits we write the same quantity $f_\lambda\,d\tau$ in two ways:
\[
\begin{array}{lll}
\toprule
\text{region} & \text{1-form } \omega & d\omega/(dw\wedge dV)\\
\midrule
\text{near the upper and lower arcs, } l<w<r & f_\lambda\,dw/U & f_\lambda\psi'(V)/U^2\\
w<l \text{ or } w>r & -(m-\lambda)\,dV & -m'\\
\bottomrule
\end{array}
\]
Both area densities are negative. Let $C$ be a periodic orbit with $I_C\ge0$ and
let $\Gamma$ be a periodic orbit outside it. Cut the closed annulus between them
along the two vertical segments $w=l$ and $w=r$. The two middle pieces lie above
the upper arc of $C$ and below its lower arc, respectively; since $\psi$ is
increasing, $U$ has the same sign in each piece as on the adjacent arc of $C$, so
the form $f_\lambda\,dw/U$ has no singularity there. On the cuts both forms
vanish. Applying Green's formula to each piece, with the outer orbit oriented
clockwise, gives
\[
I_\Gamma-I_C=-\iint_{\text{annulus}}d\omega>0 .
\]

\emph{No neutral innermost cycle.} Near the innermost cycle $C$ we compare two
open return arcs starting on $\Sigma$, using the same two cuts. All crossings of
the cuts are transversal. Hence for initial points close to $s_C$ the return arc
crosses the cuts in the same order as $C$, and its two middle parts (the upper
one cut at $\Sigma$) still have $U\ne0$. Let $T(s)$ be the return time and
$\Phi_\tau$ the flow. For $s_1<s_2$, the map
$(\theta,s)\mapsto\Phi_{\theta T(s)}(w_*,s)$, $0\le\theta\le1$,
$s_1\le s\le s_2$, parametrizes the strip between the two return arcs. It is
injective in the interior: an intersection would force one arc to meet $\Sigma$
before its end, or one arc to close up before its end, by uniqueness of
solutions. Its Jacobian is
$T(s)U(w_*,s)\exp\bigl(-\int_0^{\theta T(s)}f\,d\tau\bigr)>0$; the extra term
$\theta T'(s)\partial_\tau\Phi$ in the $s$-derivative is parallel to the flow and
does not change the determinant. So the boundary of the strip, with the outer arc
traversed forward and the inner arc backward, is negatively oriented. Cut the
strip at the crossings with $w=l$ and $w=r$. The initial and final closing
segments both lie on $\Sigma$ but belong to different pieces, so Green's formula
can be applied piece by piece. On the closing segments $dw=0$ and on the cuts
$\omega=0$. Since the area densities are negative,
\[
I_\lambda(s_2)>I_\lambda(s_1),\qquad
I_\lambda(s)=\int_0^{T(s)}f_\lambda(w(\tau))\,d\tau .
\]
The variational formula for the open return arc gives
\[
U(w_*,\Pi(s))\,\Pi'(s)=U(w_*,s)\exp\Bigl(-\int_0^{T(s)}f\,d\tau\Bigr),\qquad
\Pi(s)-s=-\int_0^{T(s)}g_1\,d\tau .
\] On $\Sigma$ introduce the increasing
coordinate $\xi$ with $d\xi=e^{-\lambda s}U(w_*,s)\,ds$. The return map in this
coordinate, $\Pi_\xi$, satisfies
\[
\Pi_\xi'(\xi(s))=\exp\Bigl[-\lambda(\Pi(s)-s)-\int_0^{T(s)}f\,d\tau\Bigr]
=e^{-I_\lambda(s)} .
\]
If $I_C=0$, then $I_\lambda(s_C)=I_C=0$, so $\Pi_\xi'>1$ to the left of the fixed
point. Integrating up to the fixed point gives $\Pi_\xi(\xi)-\xi<0$ to the left
of it, which contradicts the positive displacement to the left of the innermost
cycle. Hence $I_C>0$, and the comparison of the previous step gives $I>0$ for
every periodic orbit.

\emph{Conclusion.} If there were two periodic orbits, the return map would be
defined on the closed segment of $\Sigma$ between them. All fixed points have
multiplier less than one, so each is an isolated zero of the displacement at
which it changes sign from positive to negative. By compactness there are
finitely many such zeros, and two consecutive ones cannot both be crossings in
the same direction. This proves the lemma.
\end{proof}

\begin{remark}\label{rem:coppel}
Coppel~\cite[Theorem~2, p.~4]{Coppel88} writes the system as
$X'=F_c(X)-\phi(Y)$, $Y'=g_c(X)$ with $F_c(X)=\int_0^Xf_c$, and assumes
$Xg_c(X)>0$ for $X\ne0$, $f_c(0)>0$, $f_c/g_c$ decreasing on each side of $0$,
and $\phi\in C^1(\R)$ with $\phi(0)=0$ and $\phi'>0$. Lemma~\ref{lem:zhang} is a
variant with a strict derivative condition and does not cover Coppel's full
monotonicity assumption: for $g_c(X)=X$, $f_c(X)=1+2X^2-X^4/3$, $\phi(Y)=Y$, the
quotient $f_c/g_c$ is strictly decreasing on each side of $0$, but its derivative
$-(X-1/X)^2$ vanishes at $X=\pm1$. In our application (Lemma~\ref{lem:branch9})
the derivative is strictly negative in Coppel's coordinates, as shown at the end
of Section~\ref{subsec:branch9}. We use only Lemma~\ref{lem:zhang}.
\end{remark}

\section{The case \texorpdfstring{$0<d<B$, $d\ne S$, $k<0$}{0<d<B, d≠S, k<0}}\label{sec:transport}

In this section we assume $0<d<B$, $d\ne S$, and
\[
k:=\sgn(S-d)\,c<0 .
\]
The two antisaddles lie on different sides of the line $y=d$, and by
\eqref{eq:qE} $E\ne0$.

\subsection{A normal form}\label{subsec:normal}
Divide $x$, $y$, $b$, $d$, $e$, $S$, $B$ by $q$ and multiply time by $q$; this makes
$q=1$. If $d>S$, nothing else is done. If $d<S$, we also apply
\[
(x,y)\mapsto(x-x_B,\ B-y),\qquad x_B=B(b+B).
\]
A direct substitution shows that this keeps the form \eqref{eq:PQ} with $q=1$ and
replaces $(b,c,d,e)$ by $(-b-2B,\ -c,\ B-d,\ e+2cB-x_B)$; the equilibrium heights
become $0$, $B-S$, $B$. In both cases we obtain a system \eqref{eq:PQ} with
\[
q=1,\qquad 0<S<d<B,\qquad 0<c<2 .
\]
In the rest of this section $b,c,d,e,S,B$ denote the coefficients of this normal
form. Note that it exchanges the roles of ``above'' and ``below'' when $d<S$
originally. We put
\[
a=d-S,\quad h=B-d,\quad s=da,\quad t=d+a,\quad A=sh .
\]
From $L=-(S+B)$ and $D=SB$ in \eqref{eq:cubic} we get
\[
b=c+a-d-h,\qquad e=ah-cd,\qquad E=ah .
\]
On the line $y=d$ we have $\dot y=dE=A>0$. By Lemma~\ref{lem:geometry}, a
periodic orbit below the line surrounds the equilibrium at height $0$ and lies in
$y<S$; a periodic orbit above the line surrounds the equilibrium at height $B$ and
lies in $y>d$. We call these the lower and the upper nest.

Put $z=y-d$, $u=\log|z|$ and $v=\dot y/z$. By \eqref{eq:G},
\begin{equation}\label{eq:normal-lienard}
\dot u=v,\qquad \dot v=K(z)v-g(z),\qquad
K(z)=cz-1-\frac Az,\qquad g(z)=\frac{(z-h)(z+d)(z+a)}{z}.
\end{equation}
The traces of the Jacobian at the saddle ($z=-a$) and at the upper antisaddle
($z=h$) are
\[
T_S=K(-a)=dh-1-ca,\qquad T_B=K(h)=ch-1-s .
\]
We also put
\[
H_+=t^2h-t-cs .
\]
One checks the identity
\begin{equation}\label{eq:TS-identity}
-t^2T_S=at+ca^2(2d+a)-dH_+ .
\end{equation}

The three cases $H_+>0$; $H_+\le0$ and $T_B>0$; $H_+\le0$ and $T_B\le0$ are
treated in Sections~\ref{subsec:branch8}, \ref{subsec:branch9}
and~\ref{subsec:branch10}.

\subsection{The case \texorpdfstring{$H_+>0$}{H+>0}}\label{subsec:branch8}

\begin{lemma}\label{lem:branch8}
If $H_+>0$, each nest contains at most one periodic orbit.
\end{lemma}

\begin{proof}
Let $r>0$ be the positive root of $r+cr^2=A$ and put $\nu=r+1/c$. Then
$zK(z)=cz^2-z-A=c(z+r)(z-\nu)$.

\emph{Upper nest.} Here $Z=z>0$, $u=\log Z$, and \eqref{eq:normal-lienard} has the
form of Lemma~\ref{lem:oneroot} with
\[
C(Z)=\frac{c(Z+r)}{Z},\quad \zeta=\nu,\quad z_f=h,\quad
W(Z)=\frac{(Z+d)(Z+a)}{c(Z+r)} .
\]
Both $C$ and $W$ are positive. The derivative of $W$ multiplied by $c(Z+r)^2$ is
$Z^2+2rZ+rt-s$, so $W'>0$ as soon as $rt>s$. Now
\[
A-\frac st-c\Bigl(\frac st\Bigr)^2=\frac{sH_+}{t^2}>0,
\]
and $x\mapsto x+cx^2$ is increasing on $x>0$; hence $r>s/t$.

\emph{Lower nest.} Here $Z=-z>a$ and $u=\log Z$. In terms of $Z$,
\[
K=-\frac{c(Z-r)(Z+\nu)}{Z},\qquad g=\frac{(Z+h)(Z-d)(Z-a)}{Z},
\]
so the gain is $-C(Z)(Z-r)$ and the restoring force is $C(Z)W(Z)(Z-d)$ with
\[
C(Z)=\frac{c(Z+\nu)}{Z},\quad \zeta=r,\quad z_f=d,\quad
W(Z)=\frac{(Z-a)(Z+h)}{c(Z+\nu)} .
\]
Again $C,W>0$. The factor $(Z-a)/(Z+\nu)$ has derivative
$(a+\nu)/(Z+\nu)^2>0$ and the factor $(Z+h)/c$ is positive and increasing, so
$W'>0$. Lemma~\ref{lem:oneroot} applies to both nests.
\end{proof}

\subsection{The lower nest when \texorpdfstring{$H_+\le0$}{H+<=0}}

\begin{lemma}\label{lem:lower-empty}
If $H_+\le0$, then $T_S<0$ and the lower nest is empty.
\end{lemma}

\begin{proof}
By \eqref{eq:TS-identity}, $-t^2T_S\ge at+ca^2(2d+a)>0$. Orbits of the lower nest
lie in $z<-a$. There $K'(z)=c+A/z^2>0$, so $K(z)<K(-a)=T_S<0$. The divergence of
\eqref{eq:normal-lienard} is $K$, and Lemma~\ref{lem:dulac} with $J=0$ shows that
there is no periodic orbit.
\end{proof}

\subsection{The upper nest when \texorpdfstring{$H_+\le0$ and $T_B>0$}{H+<=0 and TB>0}}\label{subsec:branch9}

\begin{lemma}\label{lem:branch9}
If $H_+\le0$ and $T_B>0$, the upper nest contains at most one periodic orbit.
\end{lemma}

\begin{proof}
We use the slope $w=x/y$, which is defined in $y>d>0$. The equilibria have
$x=y(b+y)$, so their slopes are $b+y$. Put
\[
w_S=b+S=c-h,\qquad w_B=b+B=c+a,
\]
\[
L(w)=1-cw+w^2,\qquad N(w)=b-(1+e)w-dw^2 .
\]
Since $|c|<2$, $L(w)=(w-c/2)^2+1-c^2/4>0$. A direct computation gives
\[
\dot w=N(w)+L(w)\,y,\qquad \frac{d}{dt}\log y=dw+e+(c-w)y .
\]
At an equilibrium of height $y_0$ and slope $w_0$ we have
$N(w_0)=-y_0L(w_0)$. On the line $w=w_S$ this gives $\dot w=L(w_S)(y-S)>0$ for
$y>d$. A periodic orbit of the upper nest cannot cross this line and must
surround the equilibrium of slope $w_B>w_S$, so it lies in $w>w_S$.

Choose a positive function $J$ on $\R$ with $J'/J=(c-w)/L$, where the prime is
the derivative in $w$. Put $V=\log(y/J(w))$ and change time by $d\tau=LJ\,dt$.
The inverse change is $y=J(w)e^V$, $x=wy$, with Jacobian $y^2>0$, and the time
change is positive. Using the identity
\[
(dw+e)L-(c-w)N=-(w-w_S)(w-w_B)
\]
we obtain, with primes now denoting $d/d\tau$,
\[
w'=e^V-F(w),\qquad V'=-g_1(w),\qquad
F=-\frac{N}{LJ},\qquad g_1=\frac{(w-w_S)(w-w_B)}{L^2J}.
\]
This system is smooth on $(w_S,\infty)\times\R$, and the image of the upper
nest lies there. Since $(LJ)'/(LJ)=w/L$, differentiation in $w$ gives
\[
\frac{F'}{g_1}=\frac{wN-LN'}{(w-w_S)(w-w_B)},\qquad
\Bigl(\frac{F'}{g_1}\Bigr)'
=d-\frac{T_S\,L(w_S)}{(h+a)(w-w_S)^2}+\frac{T_B\,L(w_B)}{(h+a)(w-w_B)^2}.
\]
By Lemma~\ref{lem:lower-empty}, $T_S<0$; together with $d>0$ and $T_B>0$ all
three terms are positive. At $w_B$ we have $N(w_B)=-BL(w_B)$ and
$F'(w_B)=-T_B/(LJ)(w_B)<0$.

We apply Lemma~\ref{lem:zhang} on $I=(w_S,\infty)$ with $w_*=w_B$ and
$\psi(V)=e^V$. Then $\psi'>0$ on $\R$,
$(w-w_B)g_1=(w-w_S)(w-w_B)^2/(L^2J)>0$ for $w\ne w_B$, and
$F'(w_B)\,(F'/g_1)'<0$. So the upper nest contains at most one periodic orbit,
and if it exists it is attracting with multiplier different from one.
\end{proof}

For comparison with Coppel's formulation (Remark~\ref{rem:coppel}), put, in
the same time $\tau$,
\begin{gather*}
X=w-w_B,\qquad Y=\log F(w_B)-V,\\
F_c(X)=F(w_B)-F(w),\qquad \phi(Y)=F(w_B)(1-e^{-Y}),\qquad g_c(X)=g_1(w).
\end{gather*}
Then $X'=F_c(X)-\phi(Y)$ and $Y'=g_c(X)$. Here $F(w_B)=B/J(w_B)>0$, so
$\phi(0)=0$ and $\phi'>0$ on $\R$; moreover $Xg_c(X)>0$ for $X\ne0$,
$f_c(0)=-F'(w_B)>0$, and $(f_c/g_c)'=-(F'/g_1)'<0$ on both sides of $0$.

\subsection{The upper nest when \texorpdfstring{$T_B\le0$}{TB<=0}}\label{subsec:branch10}

\begin{proposition}\label{prop:nonpos-trace}
If $T_B\le0$, the upper nest is empty.
\end{proposition}

The proposition does not need any assumption on $H_+$; in the case division we
use it only when $H_+\le0$.

The proof compares the two sides of a periodic orbit at points of equal
potential. We work in the coordinates \eqref{eq:normal-lienard} with $z>0$ and
write
\[
V(z)=(z+d)(z+a)=z^2+tz+s .
\]
The function
\[
G(z)=\frac{z^2}2+(t-h)z+(s-th)\log z+\frac Az
\]
satisfies $dG/du=g$. It tends to $+\infty$ as $z\to0^+$ and as $z\to\infty$, and
$z=h$ is its only critical point, a nondegenerate minimum. Hence for every
$\epsilon>0$ there is exactly one pair $i<h<j$ with
$G(i)=G(j)=G(h)+\epsilon$. For such a pair put
\[
l=i+j,\quad n=ij,\quad \lambda=\frac{j-i}{\log(j/i)},\quad
D_p=\frac1{g(j)}-\frac1{g(i)}>0,
\]
\[
X=\frac{j/g(j)-i/g(i)}{D_p},\qquad
Y=A\,\frac{1/(jg(j))-1/(ig(i))}{D_p},\qquad
U=\frac{j-i}{V(i)V(j)D_p}>0 .
\]
Since $g(i)<0<g(j)$, $X$ is a weighted average of $i$ and $j$ with positive
weights, and $Y>0$. Bringing to a common denominator, and dividing the equation
$G(j)-G(i)=0$ by $j-i$, we get
\begin{equation}\label{eq:E-identities}
X-h=(s-n)U,\qquad Y-s=s(l+t)U,\qquad
\frac An=\frac l2+t-h+\frac{s-th}{\lambda}.
\end{equation}

\begin{lemma}\label{lem:E1}
If $T_B\le0$, then for every $\epsilon>0$
\begin{equation}\label{eq:E1}
\frac Kg(j)-\frac Kg(i)=D_p\,(cX-1-Y)<0 .
\end{equation}
\end{lemma}

\begin{proof}
The equality in \eqref{eq:E1} is immediate from the definitions. For the
inequality we replace the coefficient $c$ by a variable $C>0$ and study the sign
of $CX-1-Y$, keeping $i,j,d,a,h$ fixed. Only this scalar expression depends on
$C$: the pair $i,j$ is fixed, and no system or periodic orbit is considered for
other values of $C$.

\emph{Step 1: if $Ch=1+s$ and $0<C\le2$, then $CX-1-Y<0$.} Suppose
$CX-1-Y\ge0$. By the first two identities in \eqref{eq:E-identities} and
$Ch=1+s$, this means $C(s-n)\ge s(l+t)$. Hence $w:=n/s$ satisfies $0<w<1$ and
$l+t\le C(1-w)\le2(1-w)$. In particular $t<2(1-w)$ and $l+2t<4(1-w)$. Using
$A=sh$, $n=ws$ and the third identity,
\[
(1+s)\Bigl(1+\frac1w\Bigr)\le 2h\Bigl(1+\frac1w\Bigr)
=l+2t+\frac{2s-2th}{\lambda}
\le l+2t+\frac{2s-(1+s)t}{\lambda}\le l+2t<4(1-w).
\]
Here we used $2h\ge1+s$ (from $Ch=1+s$ and $C\le2$) twice, and then
$t\ge2\sqrt s$ and $1+s\ge2\sqrt s$, which give $2s-(1+s)t\le-2s<0$. But
$(1+s)(1+1/w)>1+1/w$ and $1+1/w-4(1-w)=1+(2w-1)^2/w>0$, a contradiction.

\emph{Step 2: if $C=2$ and $2h\le1+s$, then $2X-1-Y<0$.} If $n\ge s$, then
$X\le h$ and $Y>s$ by \eqref{eq:E-identities}, so $2X-1-Y<2h-1-s\le0$. Let
$n<s$. Then $X>h$ and
\[
\frac{Y-s}{X-h}=\frac{s(l+t)}{s-n}>l .
\]
To compare $l$ with $X$, write $p=-g(i)>0$ and $m=g(j)>0$, so that
$X=(jp+im)/(p+m)$. The identity
\[
\frac{d}{dz}\bigl\{(z-h)g(z)-2hG(z)\bigr\}=(z-h)^2\Bigl(3+\frac{2t}z+\frac s{z^2}\Bigr)
\]
integrated over $[i,j]$ gives $(j-h)m>(h-i)p$, which is equivalent to $l>X+h$.
Hence $Y-s>l(X-h)>X^2-h^2$, that is, $Y-X^2>s-h^2$. If $h^2\le s$, then $Y>X^2$
and $2X-1-Y<-(X-1)^2\le0$.

Let $h^2>s$. Then $th\ge2h\sqrt s>s$. Writing $g=z^2+(t-h)z+(s-th)-A/z$ and
$g_u=z\,dg/dz$, and eliminating $A/n$ by \eqref{eq:E-identities},
\[
\frac{g_u(j)-g_u(i)}{j-i}=2l+t-h-\frac An=\frac{3l}2+\frac{th-s}{\lambda}>0 .
\]
On each of the two branches $z=i(\epsilon)$ and $z=j(\epsilon)$ we have
$d(g^2)/d\epsilon=2g_u$. Integrating from $\epsilon=0$ gives $m>p$, hence
$l>2X$. Then $Y-s>2X(X-h)$, that is,
\[
Y-X^2>s-h^2+(X-h)^2 .
\]
If $Y>X^2$ we conclude as before. It remains to treat $Y\le X^2$. Then
$h<X<h+\sqrt{h^2-s}$. Multiply $i,j,d,a,h$ by a constant $\varrho>0$. The ratios
$z/h$ do not change, $g$ and the potential differences are multiplied by
$\varrho^2$, so $i,j$ remain at equal potential, and $X,Y$ become
$\varrho X,\varrho^2Y$. Put
\[
P_\varrho=2\varrho X-1-\varrho^2Y,\qquad T_\varrho=2\varrho h-1-\varrho^2s .
\]
Let $u_0=\sqrt{h^2-s}<h$. The roots of $T_\varrho$ are
$\varrho_\pm=1/(h\mp u_0)$. At $\varrho=\varrho_\pm$ the scaled data satisfy
$2(\varrho h)=1+\varrho^2s$, so Step~1 with $C=2$ gives $P_\varrho<0$. At
$\varrho=1/X$, which lies strictly between $\varrho_-$ and $\varrho_+$, we have
$P_{1/X}=1-Y/X^2\ge0$. Since $Y>0$, $P_\varrho$ is a concave quadratic in
$\varrho$, so the set where $P_\varrho\ge0$ is an interval; it contains $1/X$
and not $\varrho_\pm$, so it lies strictly between $\varrho_-$ and $\varrho_+$.
The assumption $2h\le1+s$ says $T_1\le0$, so $\varrho=1$ is not strictly between
the roots. Hence $P_1<0$.

\emph{Step 3: the actual coefficient.} We have $0<c<2$ and $T_B\le0$, that is,
$ch\le1+s$. The points $i,j$ and the numbers $X,Y$ do not depend on $c$, and
$CX-1-Y$ is increasing in $C$. Raising $C$ from $c$ to $\min(2,(1+s)/h)$ brings
us to Step~1 or Step~2. Hence $cX-1-Y<0$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:nonpos-trace}]
Suppose the upper nest contains a periodic orbit $\Gamma$. The half-lines
$\{u=\log h,\ v>0\}$ and $\{u=\log h,\ v<0\}$ start at the only equilibrium
inside $\Gamma$ and go to infinity, and on each of them all crossings have the
same direction. So, as in the proof of Lemma~\ref{lem:oneroot}, $\Gamma$ meets
each of them exactly once. To the right of $u=\log h$, every point of $\Gamma$
with $v=0$ has $\dot v=-g<0$, and to the left it has $\dot v>0$; so $\Gamma$ has
exactly one turning point on each side.

Start at the crossing of $\Gamma$ with $\{v>0\}$ and follow the two arcs of
$\Gamma$ with $v>0$ on either side of $u=\log h$. Parametrize them by the
potential difference $\epsilon$, so that they pass through the points with $z=i$
and $z=j$, and write $v_i(\epsilon)$, $v_j(\epsilon)$. We stop at the first
value of $\epsilon$ at which one of the arcs reaches its turning point. Since
$dv/du=K-g/v$ and $d\epsilon=g\,du$,
\[
\frac{dv}{d\epsilon}=\frac Kg-\frac1v,
\]
so $\mathcal D=v_j-v_i$ satisfies
\[
\mathcal D'=\frac Kg(j)-\frac Kg(i)+\frac{\mathcal D}{v_jv_i},\qquad \mathcal D(0)=0 .
\]
Near $\epsilon=0$ the factor $1/(v_jv_i)$ is bounded and $K/g=O(\epsilon^{-1/2})$
is integrable. With an integrating factor, \eqref{eq:E1} gives $\mathcal D<0$ for
$\epsilon>0$, and then $\mathcal D'<0$. Hence the right arc reaches its turning
point first, and the potential level of the right turning point is strictly
smaller than that of the left one (if they were reached at the same level,
$\mathcal D$ would return to zero).

Now do the same with the two arcs with $v<0$, starting at the crossing with
$\{v<0\}$. The product $v_jv_i$ is again positive and the same argument gives
$\mathcal D<0$ and $\mathcal D'<0$. Now $|v_j|>|v_i|$, so the left arc reaches
its turning point first, and the left turning point has the smaller potential
level. Both comparisons concern the same two turning points of $\Gamma$, which is
a contradiction. This also covers $T_B=0$.
\end{proof}

\section{Half-orbits of Li\'enard systems}\label{sec:halforbits}

This section develops the comparison method of Cao, Chen and Tang~\cite{CCT}
for Li\'enard systems. Its results are used only in Section~\ref{sec:standard}.
We cut a periodic orbit along the $y$-axis into two half-orbits. On each side
we use the potential as the independent variable; a half-orbit then becomes an
arc of a scalar equation, and we describe the arc by the half-width and the
relative midpoint of its two endpoints. Arcs are compared with arcs of model
equations whose Li\'enard primitive, written as a function of the potential, is
an affine or quadratic polynomial.

The letters used in this section ($s,t,h,r,M,q,v,A,B,P,Q,R,S,W,C,\dots$) have
the meaning given here and are unrelated to the same letters in other sections.

\medskip
\noindent\textbf{Basic hypotheses.} Let $-\infty\le a<0<b\le\infty$,
$I=(a,b)$, $I_-=(a,0)$, $I_+=(0,b)$. We assume $F,g\in C(I)$, $F(0)=g(0)=0$,
$xg(x)>0$ for $x\ne0$, and $F\in C^1(I_-\cup I_+)$. We write $f=F'$ and
$G(x)=\int_0^xg$. We count nonconstant periodic orbits in the strip $I\times\R$
of the system
\begin{equation}\label{eq:hl-system}
\dot x=y-F(x),\qquad \dot y=-g(x).
\end{equation}

\begin{proposition}[fixed curvature criterion]\label{prop:K}
Assume the basic hypotheses. If there is a real number $K$ such that
$f/g-KG$ is strictly increasing on each of $I_-$ and $I_+$, then
\eqref{eq:hl-system} has at most one periodic orbit in $I\times\R$, and if it
exists it is hyperbolic and attracting. If $f/g-KG$ is strictly decreasing on
each of $I_-$ and $I_+$, there is at most one periodic orbit, and if it exists it
is hyperbolic and repelling.
\end{proposition}

The proof is given in Section~\ref{subsec:hl-fixed}.

\subsection{Half-orbits and the return map}

\begin{lemma}\label{lem:hl-potential}
Assume the basic hypotheses. Put $U_-=\lim_{x\to a^+}G(x)$ and
$U_+=\lim_{x\to b^-}G(x)$. On each side use $u=G(x)\in(0,U_\pm)$ as coordinate,
let $x_\pm$ be the inverse branches, and put
\[
\phi_\pm(u)=F(x_\pm(u)),\qquad k_\pm=\phi_\pm'=(f/g)\circ x_\pm,\qquad
\phi_\pm(0)=0 .
\]
Orbits of \eqref{eq:hl-system} are locally unique away from the origin. If
$xF(x)\ge-Lx^2$ or $xF(x)\le Lx^2$ holds near $0$ for some $L\ge0$, then no
nonconstant periodic solution passes through the origin. One of these bounds
holds under the hypothesis of Proposition~\ref{prop:K}, and also if $k_+$ is
convex and $k_-$ concave, or $k_+$ concave and $k_-$ convex.
\end{lemma}

\begin{proof}
Since $G'=g$ is negative on $I_-$ and positive on $I_+$, both inverse branches
are $C^1$; the branch $x_-$ is decreasing. Away from the $y$-axis we may use $y$
as the independent variable:
\begin{equation}\label{eq:hl-uy}
u_y=\phi(u)-y,\qquad \frac{dt}{dy}=-\frac1{g(x_\pm(u))}.
\end{equation}
The first right-hand side is $C^1$ in $u$ and the second is continuous. Near a
point $(0,y_0)$ of the axis with $y_0\ne0$ we use $dy/dx=g(x)/(F(x)-y)$ and
$dt/dx=1/(y-F(x))$; on a small rectangle the denominators stay away from zero, and
the first right-hand side has continuous bounded $y$-derivatives of all orders.
So solutions are unique, the solution between two fixed $x$-sections depends
smoothly on its initial ordinate, and the crossing time is finite. Off the axis
$y$ is strictly monotone along orbits, and near $(0,y_0)$ the coordinate $x$ is
strictly monotone. These local charts, together with the time integrals above,
give local topological flow boxes.

Assume the first bound and put $H_0=F+Lx$, $w=y+Lx$. Since $xH_0\ge0$, the
function
\[
\mathcal V=G(x)+L\int_0^xH_0(\sigma)\,d\sigma+\frac{w^2}2
\]
is positive definite, and along \eqref{eq:hl-system}
$\dot{\mathcal V}=-gH_0-LH_0^2+Lw^2\le2L\mathcal V$. Hence a solution that is at
the origin at some time stays there for all later times. The change
$(t,y)\mapsto(-t,-y)$ replaces $F$ by $-F$ and gives uniqueness in backward time
under the second bound. Uniqueness in one time direction is incompatible with a
nonconstant periodic solution through the origin.

Under the increasing hypothesis of Proposition~\ref{prop:K}, $f/g-KG$ is bounded
above near $0$ on the right and bounded below near $0$ on the left. Multiplying
by the bounded function $g$ and using its sign gives $f\le L$ near $0$.
Integrating over intervals that do not touch $0$ and using $F(0)=0$ gives
$xF\le Lx^2$. In the decreasing case the signs are reversed. If $k_+$ is convex,
take $0<u<u_0<u_1<U_+$; the secant inequality
$k_+(u)\ge k_+(u_0)+(u-u_0)\bigl(k_+(u_1)-k_+(u_0)\bigr)/(u_1-u_0)$ gives a finite
lower bound near $0$. If $k_-$ is concave it has an upper bound near $0$. Then
$f\ge-L$, which gives the first bound. In the opposite case replace $F$ by $-F$.
\end{proof}

We now study one branch. Let $0<U\le\infty$ and let $\phi\in C([0,U))\cap
C^j((0,U))$ with $\phi(0)=0$, where $j\in\{1,2\}$ (for smooth $\phi$ any finite $j$
may be used). Write $k=\phi'$. Arcs are solutions of $u_y=\phi(u)-y$. For a
\emph{top level} $0<t<U$ let $u(y;t)$ be the solution with $u(\phi(t);t)=t$; at
$y=\phi(t)$ it has a maximum. For a \emph{base level} $0\le h<t$ let $A<B$ be the
two values of $y$ with $u(y;t)=h$, when they exist, and put
\[
r=\frac{B-A}2,\qquad M=\frac{B+A}2-\phi(h),\qquad q=r^2-M^2,\qquad v=M_r .
\]
We call $r$ the \emph{half-width} and $M$ the \emph{relative midpoint} of the
arc; for brevity we often say midpoint. Note that $t$ is a level of the
potential, not the time. Here $M_r$ is the derivative with respect to $r$ at
fixed $h$, and $D$ denotes the derivative with respect to $h$ along a fixed top
level $t$.

\begin{lemma}\label{lem:hl-top}
For every $0<h<t$ both endpoints $A<B$ exist and
\begin{equation}\label{eq:hl-top}
|M|<r,\quad |v|<1,\quad r_t>0,\qquad
Dr=-\frac rq,\quad DM=\frac Mq-k(h),\qquad r^2\ge2(t-h).
\end{equation}
For fixed $h>0$ the attained half-widths form an open interval with left end $0$,
and $M$ is jointly $C^j$ in $(h,r)$ on the open set of positive base levels.
On the axis $h=0$ we only use \emph{transversal} tops, those with
$A(0,t)<0<B(0,t)$. The set $I_\phi$ of their half-widths is empty or an open
interval; on it $M(0,\cdot)$ is $C^j$, $|M|<r$ and $|M_r|<1$. As $h\downarrow0$,
the functions $M,\partial_rM,\dots,\partial_r^jM$ converge to their values at
$h=0$, locally uniformly on compact subintervals of $I_\phi$.
\end{lemma}

\begin{proof}
From $u_{yy}=k(u)u_y-1$, every critical point of $u(\cdot;t)$ is a strict
nondegenerate maximum, so $u$ is monotone on each side of the top. If one side
stayed in $[h,t]$ forever, the solution could be continued at finite $y$, and for
unbounded $|y|$ the equation $u_y=\phi(u)-y$ would contradict $u\ge h$. So each
side crosses the level $h$ exactly once, and $A<\phi(h)<B$. Let
$\xi=\partial_tu$. Then $\xi_y=k(u)\xi$ and $\xi(\phi(t))=1$, where we used
$u_y=0$ at the top. Implicit differentiation gives
\[
A_t=-\frac{\xi(A)}{r-M}<0,\quad B_t=\frac{\xi(B)}{r+M}>0,\quad
A_h\big|_t=\frac1{r-M},\quad B_h\big|_t=-\frac1{r+M}.
\]
Hence $v=(B_t+A_t)/(B_t-A_t)$, and \eqref{eq:hl-top} follows; the last inequality
comes from $D(r^2)=-2r^2/q\le-2$. As $t\downarrow h$ the two endpoints merge at
the top, by nondegeneracy of the maximum.

For positive levels, the right-hand side $\phi(u)-y$ and the initial point
$(\phi(t),t)$ are $C^j$, so $u(y;t)$ is jointly $C^j$ in $(y,t)$. At the two
endpoints $u_y\ne0$, and the implicit function theorem applied to $u(y;t)=h$
shows that $A,B$ are jointly $C^j$ in $(h,t)$. To distinguish the two
parametrizations write $w(h,t)=(B-A)/2$ and $m(h,t)=(B+A)/2-\phi(h)$. Since
$w_t>0$, the map $(h,t)\mapsto(h,w)$ has a local $C^j$ inverse; let $t(h,r)$ be
its second component. Then $M(h,r)=m(h,t(h,r))$ is jointly $C^j$; in particular
for $j=2$, $M_r$ is jointly $C^1$. For a smooth model defined on the whole real
line only $h<t$ is needed, and by \eqref{eq:hl-top} every $r>0$ is attained,
either by fixing $h$ and letting $t\to+\infty$ or by fixing $t$ and letting
$h\to-\infty$.

Fix a top and put $c_0=\max_{[0,t]}|\phi|$. Integrating $u_y\le c_0-y$ for
$y>c_0$ and $u_y\ge-c_0-y$ for $y<-c_0$ gives $|A|,|B|\le c_0+\sqrt{2t}$. As the
base level decreases, the endpoints move outward monotonically, so the limits at
$h=0$ exist and $A(0,t)\le0\le B(0,t)$. The order of the endpoints in $t$ passes
to the axis, so the set of transversal tops is closed upward in $(0,U)$. Let
$y_0\ne0$ be a limit endpoint. Choose $\delta,\eta>0$ with
$|\phi(u)-Y|\ge m_0>0$ on $[0,\delta]\times(y_0-\eta,y_0+\eta)$, and shrink
$\delta$ so that $\delta/m_0<\eta/2$. Nearby solutions starting at $u=\delta$
in the inner half of this rectangle satisfy
\[
Y_u=\frac1{\phi(u)-Y},\qquad
Y_t(u)=Y_t(\delta)\exp\int_\delta^u\bigl(\phi(\varsigma)-Y(\varsigma)\bigr)^{-2}d\varsigma .
\]
The exponential factor lies between $e^{-\delta/m_0^2}$ and $1$. So
transversality is an open condition, and both strict signs of $A_t,B_t$ pass to
the axis. When both endpoints are transversal, $r_t(0,t)>0$; hence the
transversal tops form an open interval or the empty set, and so do their
half-widths.

Write $p(u,Y)=1/(\phi(u)-Y)$. On the rectangle above, $p$ and all its
$Y$-derivatives are continuous and bounded, and $Y(\delta,t)$ is $C^j$ in $t$.
For $j\ge2$, $(Y_{tt})_u=p_YY_{tt}+p_{YY}Y_t^2$ with initial value
$Y_{tt}(\delta,t)$, and the variation of constants formula shows that $Y_{tt}$ is
jointly continuous in $(u,t)$ on the closed strip including $u=0$. In general the
variational equation of order $\ell$ has the same linear coefficient $p_Y$ and an
inhomogeneous term built from $Y$-derivatives of $p$ and lower variations, so the
same conclusion holds for $1\le\ell\le j$. Therefore $w,m$ and their pure
$t$-derivatives up to order $j$ extend continuously to the axis; for $\phi(h)$
only continuity is used.

Given a compact interval $K\subset I_\phi$, choose transversal tops $t_0<t_1$ with
$K\subset(w(0,t_0),w(0,t_1))$. Covering the endpoint arcs for $[t_0,t_1]$ by
finitely many rectangles we may take a common $\delta>0$. By the continuity just
proved and $w_t>0$ on the axis, after shrinking $\delta$ the function $w_t$ has a
positive lower bound on $[0,\delta]\times[t_0,t_1]$, and the image of every
$w(h,\cdot)$ contains $K$. On $[0,\delta]\times K$ the unique root $t(h,r)$ of
$w(h,t)=r$ is jointly continuous, since every limit point in $[t_0,t_1]$ of the
roots along a convergent sequence $(h,r)$ solves the limit equation. Hence
$w_t$, and $w_{tt}$ when $j\ge2$, are jointly continuous at $(h,t(h,r))$.
Differentiating at fixed $h$,
\[
M_r=\frac{m_t}{w_t},\qquad M_{rr}=\frac{m_{tt}w_t-m_tw_{tt}}{w_t^3}\quad(j\ge2),
\]
evaluated at $(h,t(h,r))$; for $h=0$ these are the derivatives of the axis
functions. Higher derivatives are obtained by applying $w_t^{-1}\partial_t$
repeatedly. All these expressions are continuous on the closed strip, which gives
the uniform convergence on $K$ as $h\downarrow0$.
\end{proof}

\begin{lemma}\label{lem:hl-match}
Assume the basic hypotheses, and assume that solutions through the origin are
unique in at least one time direction. Let $J=I_{\phi_+}\cap I_{\phi_-}$ and
$\Delta(r)=M_+(0,r)-M_-(0,r)$. Periodic orbits of \eqref{eq:hl-system} in
$I\times\R$ correspond one-to-one to zeros of $\Delta$ in $J$; each of them
surrounds the origin, and isolated orbits correspond to isolated zeros. At a zero
the return map has derivative
\begin{equation}\label{eq:hl-return}
\Pi'=\frac{(1-v_+)(1+v_-)}{(1+v_+)(1-v_-)} .
\end{equation}
\end{lemma}

\begin{proof}
Along a periodic solution $\int g(x(t))\,dt=0$, so it visits both sides of the
axis. It avoids the origin, so all its crossings of the axis are transversal;
by compactness and local isolation there are finitely many per period. A right
half moves in time from an endpoint $B_+$ on the positive axis to an endpoint
$A_+$ on the negative axis, and a left half moves from $A_-$ to $B_-$. Each half
return is strictly decreasing in the ordinate of its starting point, by the
derivatives in Lemma~\ref{lem:hl-top}, so their composition is strictly
increasing. Hence the map that sends a crossing of the positive axis to the
next one permutes the finite set of crossing ordinates on the positive axis and
is strictly increasing for their usual order, so it fixes each of them. The orbit
therefore closes after one right half and one left half.
Conversely, $\Delta=0$ gives the same pair $A=M-r$, $B=M+r$ on both sides; the
two halves join uniquely, in the time coordinate of Lemma~\ref{lem:hl-potential},
and the total time is finite. Each half is the graph of the single-valued function
$x_\pm(u(y))$ over $A<y<B$, on its own side of the axis, and the region between the
two graphs is a bounded open set containing $(0,0)$.

Fix a matching value $r_0$ and take a small section on $\{x=0,\ y>0\}$ through
$B_0=B_+(r_0)$, parametrized by the ordinate. Put
$A_\pm(r)=M_\pm(0,r)-r$ and $B_\pm(r)=M_\pm(0,r)+r$. By Lemma~\ref{lem:hl-top},
$B_\pm'=1+v_\pm>0$ and $A_\pm'=v_\pm-1<0$. After shrinking the section so that the
first half lands in the domain of the second, the first return map is
\[
\Pi=(B_-\circ A_-^{-1})\circ(A_+\circ B_+^{-1}).
\]
Both half returns are local $C^1$ diffeomorphisms, and $C^2$ if the branch profiles
are $C^2$. Starting from $B_+(r)$, put $s=A_-^{-1}(A_+(r))$. If
$\Pi(B_+(r))=B_+(r)$, the two halves have the same upper and the same lower
endpoint; subtracting the endpoints gives $2s=2r$, and the midpoints give
$\Delta(r)=0$. Conversely, $\Delta(r)=0$ gives $s=r$ and $B_+(r)$ is a fixed
point. From each point of the given closed orbit we flow to the next passage
through $B_0$; by the local flow boxes of Lemma~\ref{lem:hl-potential} and
transversality at $B_0$, orbits from a small neighbourhood of that point also
pass through the section. Covering the closed orbit by finitely many such
neighbourhoods shows that every nearby closed orbit passes through the section.
Conversely, fixed points tending to $B_0$ give halves that converge to the given
orbit by continuous dependence. Hence the periodic orbit is isolated if and only
if $B_0$ is an isolated fixed point, and since $B_+$ is locally invertible, if and
only if $r_0$ is an isolated zero of $\Delta$. The chain rule applied to the two
half returns gives the product of $(v_+-1)/(v_++1)$ and $(v_-+1)/(v_--1)$, which
is \eqref{eq:hl-return}.
\end{proof}

\subsection{Comparison with constant curvature}\label{subsec:hl-fixed}

\begin{lemma}\label{lem:hl-angle}
Let $\phi$ be as in Lemma~\ref{lem:hl-top} with $j=1$. Along a fixed top,
parametrize the arcs from the inside out by the half-width $s$, and put
$\theta=\artanh(M/s)$ and $\mathcal L=\artanh v$. In this lemma a prime denotes
$d/ds$ along the top. Then
\begin{equation}\label{eq:hl-angle}
\begin{gathered}
h'=-s\sech^2\theta,\qquad
\theta'=k(h)-\frac{\sinh(2\theta)}s,\\
\mathcal L(s)=\int_0^s\frac{\sinh(2\theta(\sigma))}\sigma\,d\sigma,\qquad
\theta(s)=\frac{k(t)s}3+o(s).
\end{gathered}
\end{equation}
\end{lemma}

\begin{proof}
At the top put $\eta=y-\phi(t)$. From $u_{yy}=-1$ at the top we get
$u_y=-\eta+o(\eta)$; inserting this into $u_{yy}=k(u)u_y-1$ and integrating twice
gives $u=t-\eta^2/2-k(t)\eta^3/6+o(\eta^3)$. With $\rho=\sqrt{2(t-h)}$, the two
endpoints are $\eta_\pm=\pm\rho-k(t)\rho^2/6+o(\rho^2)$. Subtracting $\phi(h)$ gives
$M=k(t)\rho^2/3+o(\rho^2)$ and $s=\rho+o(\rho^2)$. For smooth profiles depending
smoothly on parameters, write $2(t-u)=\eta^2\mathcal B(t,\eta)$ with
$\mathcal B(t,0)=1$; by Taylor's formula with integral remainder and inversion of
$\eta\sqrt{\mathcal B}$, these expansions have smooth remainders and can be
differentiated in the parameters.

The first two formulas follow from \eqref{eq:hl-top} with $M=s\tanh\theta$. To
avoid $M_{rr}$, write $\mathcal L=\frac12\log\bigl(B_t/(-A_t)\bigr)$. The
equation for $\xi$ gives $D\log|A_t|=(s-M)^{-2}$ and $D\log B_t=(s+M)^{-2}$, so
$D\mathcal L=-2sM/q^2$. Dividing by $Ds=-s/q$ gives
$\mathcal L'=2M/q=\sinh(2\theta)/s$. The values of $\xi$ at the two endpoints tend
to $1$ at the top and $M=o(s)$, so $\mathcal L(0^+)=0$. The integrand is bounded
near $0$, and at a transversal axis endpoint both angles are finite, so the
integral formula holds there as well.
\end{proof}

\begin{lemma}\label{lem:hl-model}
Let $K,z\in\R$. Consider the profile $zu+Ku^2/2$ on the whole real line with top
level $0$. Along this top let $h_K(s,z)$ be the base level at half-width $s$, let
$j_K=z+Kh_K$ be the slope there, and let $\Theta_K$ be the angle. For every $s>0$
the map $z\mapsto\Theta_K(s,z)$ is a smooth bijection onto $\R$. Let
$Z_K(s,\theta)$ be its inverse and $J_K(s,\theta)=j_K(s,Z_K(s,\theta))$. Then
$(J_K)_\theta>0$.
\end{lemma}

\begin{proof}
All half-widths are attained, and by Lemma~\ref{lem:hl-top} on the whole line
and the inverse function theorem the data are smooth, also in $K$. By
\eqref{eq:hl-angle}, $(j_K)_s=-Ks\sech^2\Theta_K$, so $|j_K-z|\le|K|s^2/2$. If
$K\ne0$, the model is the profile $Ku^2/2$ with top $t=z/K$, after a shift of
the potential coordinate and the subtraction of a constant (with the
corresponding shift of $y$). For the latter profile the base level $\bar h$ at
fixed half-width satisfies $\bar h_t=-r_t/(Dr)>0$. So $j_K=K\bar h$ has
$(j_K)_z>0$. For $K=0$ this derivative is $1$. Put $p=(\Theta_K)_z$. By
\eqref{eq:hl-angle},
\[
p_s+\frac{2\cosh(2\Theta_K)}s\,p=(j_K)_z,\qquad p=\frac s3+O(s^2).
\]
A positive integrating factor gives $p>0$. Fix a final width $r$. For large
positive $z$, $j_K$ is positive on $(0,r]$, so the initially positive angle cannot
reach zero. Given $T>0$, on $[r/2,r]$ while $0\le\Theta_K\le T$ the derivative of
$\Theta_K$ is at least $z-|K|r^2/2-2\sinh(2T)/r$; making this larger than $2T/r$
forces the final angle above $T$. The reflection $(\phi,y)\mapsto(-\phi,-y)$
maps $(K,z,\Theta)$ to $(-K,-z,-\Theta)$ and gives unboundedness in the negative
direction. The inverse function theorem and $(J_K)_\theta=(j_K)_z/p$ finish the
proof.
\end{proof}

\begin{lemma}\label{lem:hl-compare}
Let $\phi$ be as in Lemma~\ref{lem:hl-top} with $j=1$, and fix a top. If
$k(u)-Ku$ is nondecreasing, then the label $z(s)=Z_K(s,\theta(s))$ of the actual
angle is nonincreasing in $s$. If $k(u)-Ku$ is strictly increasing, then for every
final width $r$ and every $0<s<r$ we have $\theta(s)>\Theta_K(s,z(r))$. The final
point may be a transversal axis endpoint. For the opposite monotonicity the
inequalities are reversed.
\end{lemma}

\begin{proof}
Write $\eta(s)=k(h(s))-Kh(s)$, $E=k(h)-J_K(s,\theta)$ and
$a_0=(J_K)_\theta>0$. Differentiating $\Theta_K(s,z(s))=\theta(s)$ gives
$z'=E/(\Theta_K)_z$. Differentiating $j_K(s,z(s))$ along the actual angle gives
$Kh'+a_0E$, because the same angle gives the same $h'$. Hence
\begin{equation}\label{eq:hl-E}
dE+a_0E\,ds=d\eta,\qquad
E(s)=\int_{(0,s]}\exp\Bigl(-\int_\sigma^sa_0\,d\varsigma\Bigr)d\eta(\sigma).
\end{equation}
We first take only $h(s)>0$ in \eqref{eq:hl-E}. For the initial value: for every
$\delta>0$, \eqref{eq:hl-angle} places the actual angle near the top between the
angles with labels $k(t)\pm\delta$, so $z(0^+)=k(t)$ and $E(0^+)=0$. On
$[\epsilon,s]$, $E$ is continuous and of bounded variation. With the $C^1$ positive
factor $\mathcal B=\exp(\int_\epsilon^{\cdot}a_0)$, integration by parts gives
$d(\mathcal BE)=\mathcal B\,dE+E\mathcal B'\,ds=\mathcal B\,d\eta$. Since
$d\eta$ is the signed measure of a continuous monotone function, finite on
$[0,s]$, the kernel lies in $(0,1]$ and the initial term is at most $|E(\epsilon)|$,
we may let $\epsilon\downarrow0$. In the strictly increasing case $h$ decreases,
so $d\eta$ has negative mass on every interior subinterval; hence $E<0$ and
$z'<0$. The ordering of the labels gives the comparison of angles. If the final
point is on the axis, transversality makes $z(r)=Z_K(r,\theta(r))$ finite, and for
$s<\sigma<r$ we have $z(s)>z(\sigma)\ge z(r)$. In this way only the angle and the
label are passed to the axis limit, which allows $k$ to be unbounded at $0$. The
weak and the reversed cases are the same. If $k\in C^1$, the same equation holds
for every $K$ without any monotonicity assumption, with
$d\eta=-s\sech^2\theta\,(k'(h)-K)\,ds$ in \eqref{eq:hl-E}; this density is
integrable below the top at every positive base level.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:K}]
In the potential coordinate the increasing hypothesis says that $k_+-Ku$ is
strictly increasing and $k_--Ku$ is strictly decreasing. (The branch $x_-$
reverses orientation.) Let $r\in J$ be a matching half-width. The two final
angles are equal, so the two final labels are equal, say $z_*$.
Lemma~\ref{lem:hl-compare} gives $\theta_+(s)>\Theta_K(s,z_*)>\theta_-(s)$ for
$0<s<r$, and \eqref{eq:hl-angle} gives $v_+>v_-$. So $\Delta'>0$ at every zero of
$\Delta$, and \eqref{eq:hl-return} lies strictly between $0$ and $1$. On the
interval $J$, a differentiable function whose derivative is positive at every
zero has at most one zero: between two zeros it would be positive just after the
first and negative just before the second, so it would have a zero in between
reached from positive values, where its left derivative is nonpositive. Hence there is at most
one periodic orbit, and it is hyperbolic and attracting, since the return map is a
contraction near its fixed point. In the decreasing case $\Delta'<0$ and $\Pi'>1$
at every zero, and the same argument with the inverse return map gives a
hyperbolic repelling orbit.
\end{proof}

\subsection{Quadratic models fitted to the midpoint and its derivative}

For $\lambda,\kappa\in\R$ and $r>0$ let $H(\lambda,\kappa,r)$ be the midpoint of
the arc of the profile $\lambda u+\kappa u^2/2$ (defined on the whole line) with
base level $0$ and half-width $r$. Put
\[
P=H_\lambda,\quad Q=H_\kappa,\quad R=P_r,\quad S=Q_r,\quad \mathcal J=PS-QR .
\]

\begin{lemma}\label{lem:hl-fit}
The map $(\lambda,\kappa,r)\mapsto(H,H_r,r)$ is a smooth diffeomorphism onto
$\{r>0,\ |H|<r,\ |H_r|<1\}$, and $P,Q,R,S,\mathcal J>0$. For given $r,M,\kappa$
let $\widehat v(r,M,\kappa)$ be the value of $H_r$ for the model with $H=M$.
Then
\begin{equation}\label{eq:hl-vhat}
\widehat v_M=\frac RP,\qquad \widehat v_\kappa=\frac{\mathcal J}P>0 .
\end{equation}
\end{lemma}

\begin{proof}
First fix $r$ and vary the profile as $\phi+\epsilon\psi$ with $\psi(0)=0$. Write
the endpoints as $a_0=M-r<0<b_0=M+r$. The initial value, the top level and the
endpoints are smooth by Lemma~\ref{lem:hl-top} and $r_t>0$. The first variation
$\eta$ of $u$ as a function of $y$ satisfies $\eta_y=k(u)\eta+\psi(u)$, and at the
endpoints $\eta(a_0)=a_0\,\delta M$, $\eta(b_0)=b_0\,\delta M$ (differentiate
$u(a_0)=u(b_0)=0$). Hence
\begin{equation}\label{eq:hl-deltaM}
\delta M=\frac{\int_{a_0}^{b_0}\mathcal B(y)\psi(u(y))\,dy}{b_0\mathcal B(b_0)-a_0\mathcal B(a_0)},\qquad
\mathcal B(y)=\exp\Bigl(-\int_{a_0}^yk(u(\varsigma))\,d\varsigma\Bigr).
\end{equation}
For $\psi=u$ and $\psi=u^2/2$ both integrals are positive, so $P,Q>0$. Given $M$,
Lemma~\ref{lem:hl-model} determines a unique top label for the final angle
$\artanh(M/r)$; shifting the base level to $0$ gives a model with $H=M$ and base
slope $\lambda=j_\kappa(r,z)$. Since $P>0$ this model is unique and depends
smoothly on the data. Then
\[
\artanh\widehat v=\mathcal L_\kappa(r,z),\qquad
\mathcal L_\kappa(r,z)=\int_0^r\sinh\bigl(2\Theta_\kappa(s,z)\bigr)\frac{ds}s .
\]
We have $(\mathcal L_\kappa)_z>0$, because $(\Theta_\kappa)_z>0$ and it equals
$s/3+O(s^2)$ near $0$, which allows differentiation under the integral sign
locally uniformly. With $r,\kappa$ fixed, $\lambda=j_\kappa(r,z)$ gives
$R=\partial_\lambda H_r=(1-H_r^2)(\mathcal L_\kappa)_z/(j_\kappa)_z>0$.

Next fix $r,M$ and put $\theta_*=\artanh(M/r)$. For curvature $\kappa+\delta$ the
model with final angle $\theta_*$ has top label $\zeta(\delta)=Z_{\kappa+\delta}(r,\theta_*)$
and angle $\theta_\delta(s)=\Theta_{\kappa+\delta}(s,\zeta(\delta))$ along its
top. Label all points with the reference curvature $\kappa$:
$z_\delta(s)=Z_\kappa(s,\theta_\delta(s))$. Then
$z_\delta(r)=Z_\kappa(r,\theta_*)=:z_*$ does not depend on $\delta$, and
$\theta_0(s)=\Theta_\kappa(s,z_*)$. For $\delta>0$, Lemma~\ref{lem:hl-compare}
gives $\theta_\delta>\theta_0$ on $0<s<r$, and the forcing density in
\eqref{eq:hl-E} is $-\delta s\sech^2\theta_\delta$.

Take $0<a_1<b_1<c_1<r$. The model equation and its initial values at the top are
smooth in the coefficients. Lemma~\ref{lem:hl-top} on the whole line gives two
transversal endpoints for every $s>0$, and $\partial_hs=-s/q\ne0$ along a fixed
top. Solving successively for the endpoints and the base level shows that
$\Theta_K(s,z)$ is smooth in $(K,s,z)$, and $(\Theta_K)_z>0$ from
Lemma~\ref{lem:hl-model} then shows that $Z_K$ is smooth in $(K,s,\theta)$. Hence
on the compact rectangle $[a_1,r]\times[0,\delta_0]$ (with $\delta_0>0$ fixed),
$\theta_\delta(s)$ and $z_\delta(s)$ are jointly continuous. The continuous
function $(J_\kappa)_\theta(s,\theta_\delta(s))$ has a finite upper bound $A_1$,
and the positive function $s\sech^2\theta_\delta(s)$ has a positive lower bound
$q_1$. Let $K_z$ be a closed interval containing all $z_\delta(s)$ and $z_*$;
on $[a_1,r]\times K_z$ we also have $0<m_1\le(\Theta_\kappa)_z\le M_1$. None of
these bounds depends on $\delta$.

Keeping in \eqref{eq:hl-E} only the negative forcing on $[a_1,b_1]$ gives
$E_\delta(s)\le-c_2\delta$ on $[b_1,r]$, with $c_2=(b_1-a_1)q_1e^{-A_1r}>0$.
Integrating $z_\delta'=E_\delta/(\Theta_\kappa)_z$ backward from the common final
point gives $z_\delta(s)-z_*\ge c_2(r-c_1)\delta/M_1$ on $[b_1,c_1]$. The mean
value theorem between these labels gives
$\theta_\delta(s)-\theta_0(s)\ge m_1c_2(r-c_1)\delta/M_1$. By
\eqref{eq:hl-angle}, and since the derivative of $\sinh(2x)$ is at least $2$, the
increase of the final $\mathcal L$ is at least this bound times $2\log(c_1/b_1)$.
Divide by $\delta$ and let $\delta\to0$. Since the solution of $H=M$ is smooth and
$\widehat v=\tanh\mathcal L$ has positive derivative at finite $\mathcal L$, we get
$\partial_\kappa\widehat v>0$. Implicit differentiation of $H=M$ gives
\eqref{eq:hl-vhat}, and also $\mathcal J>0$ and $S=(\mathcal J+QR)/P>0$.

Finally we prove surjectivity. Suppose that for some $\kappa_i\uparrow+\infty$ the
final values of $\mathcal L$ stay bounded above, for the same $M,r$, and let
$\theta_i$ be the corresponding angles. The functions
$f_i(s)=\sinh(2\theta_i(s))/s$ increase pointwise in $i$ and $\int_0^r(f_i-f_1)$ is
bounded, so by monotone convergence $\theta_i$ has a finite limit almost
everywhere. Choose $0<a'<b'<c'<d'<r$ in this set of full measure. On $[a',b']$
and on $[c',d']$ the integrals of $j_i=\theta_i'+f_i$ are bounded above and below
(the angles at the end points are bounded and the total integral of $f_i-f_1$ is
bounded). Discarding finitely many terms we may assume $\kappa_i>0$; then
$j_i'=-\kappa_is\sech^2\theta_i<0$, so $j_i(b')$ is at most the mean of $j_i$ over
$[a',b']$ and $j_i(c')$ is at least the mean over $[c',d']$. On the other hand
\[
j_i(b')-j_i(c')=\kappa_i\int_{b'}^{c'}s\sech^2\theta_i\,ds\longrightarrow+\infty,
\]
because by dominated convergence the integral tends to a positive limit. This is
a contradiction. The reflection, which changes the signs of $M$ and $\kappa$,
gives $\mathcal L\to-\infty$ at the other end. So $\widehat v$ takes all values
in $(-1,1)$. The local smooth inverses given by $\mathcal J>0$ fit together into
a global smooth inverse of the bijection.
\end{proof}

\begin{lemma}\label{lem:hl-det}
In the setting of Lemma~\ref{lem:hl-fit}, $r$-derivatives are taken at fixed
$(\lambda,\kappa)$. Put
\begin{gather*}
q=r^2-H^2,\qquad \alpha=\frac rq,\qquad D_0=\kappa\partial_\lambda-\alpha\partial_r,\\
\gamma=\frac{r^2+H^2+2rHH_r}{q^2},\qquad W=RS_r-SR_r,\qquad C=\frac R{\mathcal J}.
\end{gather*}
Then $C_r=-PW/\mathcal J^2$. Near $r=0$, $W=16r^3/45+O(r^4)$, uniformly for
parameters in compact sets. At a point where $W=0$, with $\sigma_0=R_r/R$,
\begin{equation}\label{eq:hl-D0W}
D_0W=-\mathcal J\,(\gamma_{rr}-\sigma_0\gamma_r).
\end{equation}
\end{lemma}

\begin{proof}
Shifting the base level $h$ to $0$ changes the base slope to $\lambda+\kappa h$
and does not change the relative midpoint. So $D_0$ is the derivative of the model
with respect to the base level along a fixed top. By \eqref{eq:hl-top},
\begin{equation}\label{eq:hl-D0H}
D_0H=\frac Hq-\lambda,\qquad \kappa P+\lambda=\frac{rH_r+H}q .
\end{equation}
Differentiating gives $D_0P=\gamma P-1$ and $D_0Q=\gamma Q-P$ (the
$\partial_\lambda$-term of $\partial_\kappa D_0$ contributes $-P$). Using
$D_0T_r=(D_0T)_r+\alpha_rT_r$ we obtain
\[
\begin{aligned}
D_0R&=(\gamma+\alpha_r)R+\gamma_rP,\\
D_0S&=(\gamma+\alpha_r)S+\gamma_rQ-R,\\
D_0R_r&=(\gamma+2\alpha_r)R_r+(2\gamma_r+\alpha_{rr})R+\gamma_{rr}P,\\
D_0S_r&=(\gamma+2\alpha_r)S_r+(2\gamma_r+\alpha_{rr})S+\gamma_{rr}Q-R_r .
\end{aligned}
\]
The product rule gives $D_0W=(2\gamma+3\alpha_r)W+\gamma_r\mathcal J_r-\gamma_{rr}\mathcal J$.
From $\mathcal J_r=PS_r-QR_r$ we get the formula for $C_r$. If $W=0$, then
$S_r=\sigma_0S$ and $\mathcal J_r=\sigma_0\mathcal J$, which gives
\eqref{eq:hl-D0W}.

The scaling $u=r^2\tilde u$, $y=r\tilde y$ gives
$H(\lambda,\kappa,r)=rH(\lambda r,\kappa r^3,1)$. At unit half-width and zero
parameters the arc is $\tilde u=(1-\tilde y^2)/2$, and \eqref{eq:hl-deltaM} gives
$P(0,0,1)=1/3$ and $Q(0,0,1)=1/15$. Hence $P=r^2(1/3+O(r))$ and
$Q=r^4(1/15+O(r))$, where the brackets are smooth functions of the parameters and
$r$. Differentiating twice gives $R=2r/3+O(r^2)$, $R_r=2/3+O(r)$,
$S=4r^3/15+O(r^4)$ and $S_r=4r^2/5+O(r^3)$. Substituting gives the leading term of
$W$.
\end{proof}

\begin{lemma}\label{lem:hl-endpoint}
Let $\kappa>0$, and write $\lambda=d$ and $\kappa=2b_0$. Let the endpoints of the
model arc be $-m$ and $n$, that is, $m=r-H$ and $n=r+H$. Keep the model
coefficients fixed and use $m$ as coordinate ($m_r=1-H_r>0$). Put
\[
\ell=n_m=\frac{1+H_r}{1-H_r},\qquad w=\frac{\ell_m}\ell,\qquad
\mathscr S=w_m-\frac{w^2}2,
\]
and
\[
\begin{aligned}
X&=\frac{\ell/m-1/n}{1+\ell},& Z&=\frac{\ell m-n}{1+\ell},&
\gamma&=\frac{\ell/m^2+1/n^2}{1+\ell},\\
D_*&=(m-n)\mathscr S+\Bigl[1-\frac{2n}m+\ell\Bigl(\frac{2m}n-1\Bigr)\Bigr]w+\frac{(m+n)w^2}2,\\
w_*&=\frac{2(\ell m^4-2\ell m^3n+2mn^3-n^4)}{m^2n^2(m+n)}.
\end{aligned}
\]
Then $X=d+\kappa P$, $Z=dP+3\kappa Q$, and
\begin{equation}\label{eq:hl-det}
X_mZ_{mm}-Z_mX_{mm}=\frac{\ell^2(m+n)^2D_*}{m^2n^2(1+\ell)^3}=\frac{3\kappa^2}{m_r^3}\,W .
\end{equation}
If $W=0$ and $m\ne n$, then
\begin{equation}\label{eq:hl-gamma}
\gamma_{rr}-\sigma_0\gamma_r
=m_r^2\,\frac{\ell(m+n)^2}{(1+\ell)m^2n^2}\cdot\frac{w_*-w}{m-n}.
\end{equation}
\end{lemma}

\begin{proof}
The formula for $X$ is \eqref{eq:hl-D0H}, and the scaling identity gives
$rH_r-H=dP+3\kappa Q=Z$. Substituting $r=(m+n)/2$, $H=(n-m)/2$,
$H_r=(\ell-1)/(\ell+1)$ into $\gamma$ of Lemma~\ref{lem:hl-det} gives the endpoint
form of $\gamma$. On rational functions of $m,n,\ell,w$ let
\[
\mathcal D=\partial_m+\ell\,\partial_n+\ell w\,\partial_\ell+\Bigl(\mathscr S+\frac{w^2}2\Bigr)\partial_w .
\]
Then $Z_m=\ell w(m+n)/(1+\ell)^2$ and
$X_m=\ell(n^{-2}-m^{-2})/(1+\ell)+Z_m/(mn)$. Applying $\mathcal D$ to these two
expressions and bringing to a common denominator gives the first equality in
\eqref{eq:hl-det}. For the second, express $X,Z$ through $P,Q$; the change of
coordinate $r\mapsto m$ contributes the factor $1/m_r^3$. In particular
$X_m=\kappa R/m_r>0$.

For \eqref{eq:hl-gamma}, the chain rule and the elimination of $m_{rr}$ by means
of $\sigma=X_{mm}/X_m$ show that the left side equals
$m_r^2(\gamma_{mm}-\sigma\gamma_m)$. Explicitly, let
\[
s_0=-\frac{\bigl[1-2n/m+\ell(2m/n-1)\bigr]w+(m+n)w^2/2}{m-n},
\]
which is the value of $\mathscr S$ given by $D_*=0$. Applying $\mathcal D$ and
$\mathcal D^2$ to $X$ and $\gamma$ one obtains the rational identity
\[
\Bigl[(\mathcal DX)\,\mathcal D^2\gamma-(\mathcal D^2X)\,\mathcal D\gamma\Bigr]_{\mathscr S=s_0}
=(\mathcal DX)\,\frac{\ell(m+n)^2(w_*-w)}{(1+\ell)m^2n^2(m-n)} .
\]
The denominators involve only $m$, $n$, $\ell+1$, $m-n$ and the positive factor
$X_m$, and $w=0$ is allowed. (This identity is one of the checks in
Appendix~\ref{app:checks}.)
\end{proof}

\begin{lemma}\label{lem:hl-schwarz}
In the setting of Lemma~\ref{lem:hl-endpoint}, with $b_0=\kappa/2>0$,
\begin{equation}\label{eq:hl-schw}
\mathscr S=2b_0(m+n\ell^2)+\frac{d^2}2(\ell^2-1)-d\Bigl(\frac1m+\frac{\ell^2}n\Bigr)
+\frac32\Bigl(\frac{\ell^2}{n^2}-\frac1{m^2}\Bigr).
\end{equation}
If $d<0$ and $d^2\ge4b_0m$, then with $\nu=\sqrt{d^2/4-b_0m}$,
\begin{equation}\label{eq:hl-wbound}
w\le\frac1m-\frac\ell n+d\ell-2\nu .
\end{equation}
\end{lemma}

\begin{proof}
On the arc put $V=\exp\bigl[-\int_{-m}^y(b_0u+d/2)\bigr]>0$ and $U=uV$. From
$u_y=du+b_0u^2-y$,
\[
U'=\frac d2U-yV,\qquad V'=-b_0U-\frac d2V .
\]
Near the two nonzero endpoints, eliminating $V$ gives
$U''=U'/y+(b_0y+d^2/4-d/(2y))U$. Take a fundamental pair of solutions of the
regular first order system, the first one being the arc above. Their Wronskian
$\Omega$ is a nonzero constant (the system has zero trace). At the two ends, where
$U_1=0$, we have $U_2=-\Omega/V_1\ne0$, and nearby $p=U_1/U_2$ satisfies
$p'=y\Omega/U_2^2\ne0$. The arc with a nearby left endpoint $-\tilde m$ is a linear
combination of the fundamental solutions; taking $U_1-p(-\tilde m)U_2$ as its first
component, it vanishes at the right transversal endpoint as well, and the
corresponding combination of the $V$'s does not vanish near the original compact
arc. Hence $p(n(\tilde m))=p(-\tilde m)$, and the ratio $p$ only needs to be
defined near the endpoints.

Write $\{p,y\}=(p''/p')'-(p''/p')^2/2$ for the Schwarzian derivative. The
substitution $U=\sqrt{|y|}\,\widetilde U$ gives $\widetilde U''=B_0\widetilde U$ with
$B_0=b_0y+d^2/4-d/(2y)+3/(4y^2)$. For a ratio of two solutions,
$p''/p'=-2\widetilde U_2'/\widetilde U_2$, so $\{p,y\}=-2B_0$. The chain rule
$\{p\circ h,m\}=\{p,h(m)\}h'^2+\{h,m\}$ applied to the identity between the two
endpoints gives $\mathscr S=\{n,m\}=\{p,-m\}-\ell^2\{p,n\}$, which is
\eqref{eq:hl-schw}. Only the regular first order system is ever continued across
$y=0$.

From $u(-m;m)=0$ we get $u_m(-m;m)=m$. The variational equation
$u_{my}=(d+2b_0u)u_m$ gives $u_m(y)=mV(-m)^2/V(y)^2$, and $\ell=u_m(n)/n$. Hence
\[
\log\ell=\log\frac mn+\int_{-m}^n(d+2b_0u)\,dy,\qquad
w=\frac1m-\frac\ell n+d(1+\ell)+2b_0mV(-m)^2\int_{-m}^nV^{-2}.
\]
Also $V''=(b_0y+d^2/4)V$. Put $s=y+m$ and $v(s)=V(y)/V(-m)$. Under the hypotheses
of \eqref{eq:hl-wbound}, $v''=(\nu^2+b_0s)v$, $v(0)=1$, $v'(0)=-d/2$. Let
$K_\nu(s)=\sinh(\nu s)/\nu$ ($K_\nu(s)=s$ if $\nu=0$) and
$v_0=\cosh(\nu s)-dK_\nu(s)/2>0$. Variation of constants gives
$v-v_0=b_0\int_0^sK_\nu(s-\varsigma)\varsigma v(\varsigma)\,d\varsigma\ge0$. So the
normalized integral of $v^{-2}$ is at most $\int_0^\infty v_0^{-2}=1/(\nu-d/2)$;
for $\nu>0$ this is computed with the substitution $\tanh(\nu s)$, and for $\nu=0$
directly. Using $2b_0m/(\nu-d/2)=-d-2\nu$ gives \eqref{eq:hl-wbound}.
\end{proof}

\begin{lemma}\label{lem:hl-sign}
If $\kappa>0$ and $W=0$, then $\gamma_{rr}-\sigma_0\gamma_r>0$.
\end{lemma}

\begin{proof}
By \eqref{eq:hl-det}, $D_*=0$. Along the given top the model slope $j$ is strictly
decreasing, with final value $d$. The angle equation can be written
$\theta'+c\theta=j$ with $c=\sinh(2\theta)/(s\theta)>0$ ($c=2/s$ at $\theta=0$);
integrating from $\epsilon>0$, the initial term is at most
$|\theta(\epsilon)|\to0$. The following three cases cover all endpoints.

\emph{Case 1: $m\le n$.} The final angle is nonnegative, so the slope at the top
is positive: otherwise $j$ would be negative in the interior and the positive
kernel would make the final angle negative. The angle starts on the positive side;
if it reached zero early, $j\le0$ at that moment and $j<0$ afterwards, so it could
not return to a nonnegative final value. Hence $\theta>0$ in the interior, and
\eqref{eq:hl-angle} gives a final $\mathcal L>0$ and $\ell=e^{2\mathcal L}>1$.
Along the arcs with fixed parameters and base level $0$, the top level $t$
increases strictly with $r$, and the top slope is $z=d+\kappa t$. Therefore
$\mathcal L_r=\sinh(2\theta)/r+\kappa t_r(\mathcal L_\kappa)_z>0$ and
$w=2\mathcal L_r/m_r>0$. If $m=n$, then $D_*=(\ell-1)w+mw^2>0$, a contradiction.
If $m<n$, write $\zeta=m/n<1$; the numerator of $w_*$ has the sign of
$\ell\zeta^3(\zeta-2)+2\zeta-1$, which is at most $(\zeta-1)^3(\zeta+1)<0$. So
$w_*<0<w$ and $m-n<0$, and \eqref{eq:hl-gamma} gives a positive sign.

\emph{Case 2: $m>n$ and $\ell\ge1$.} The final angle is negative, which forces
$d<0$: otherwise the decreasing $j$ would be positive before the end and the
positive kernel would make the final angle positive. In \eqref{eq:hl-schw} every
group is nonnegative and the first is positive, so $\mathscr S>0$. We show that
$w\ge0$ in this region. Fix $d,\kappa$. The image of $m(r)$ is an interval with
left end $0$, and initially $\mathcal L=2dr/3+O(r^2)$ (the smooth expansion of
Lemma~\ref{lem:hl-angle}, the top slope tending to $d$), so $\ell<1$. On any open
component of $\{m>n,\ \ell>1\}$ we have $(m-n)_m=1-\ell<0$, so its left end
satisfies $m-n>0$ and $\ell=1$, and $w\ge0$ there. In the interior
$w_m=\mathscr S+w^2/2>0$, so $w>0$. If $w<0$ at a point with $m>n$ and $\ell=1$,
then just to the left $\ell>1$ and $w<0$, a contradiction; if $w=0$ there, then
$\ell_{mm}=w_m=\mathscr S>0$ at that point, which gives the same contradiction.
So $w\ge0$. With $\zeta=m/n>1$, the coefficient of $w$ in $D_*$ is
$1-2/\zeta+\ell(2\zeta-1)\ge2\zeta-2/\zeta>0$, so $D_*>0$, and this case does not
occur.

\emph{Case 3: $m>n$ and $0<\ell<1$.} As before $d<0$. Fix the current value of
$n$ as a scaling constant $N_0$ and put $y=N_0\tilde y$, $u=N_0^2\tilde u$. The new
parameters are $N_0d$ and $N_0^3b_0$, and $w,w_*,\mathscr S,D_*$ are multiplied by
$N_0,N_0,N_0^2,N_0$. So we may assume $n=1$ and $m=z>1$ at this point. Then
\[
w_*=\frac{2[\ell z^3(z-2)+2z-1]}{z^2(z+1)}>0 .
\]
This is clear for $z\ge2$; for $1<z<2$, replacing $\ell$ by $1$ lowers the bracket
to $(z-1)^3(z+1)>0$. We show that $w\ge w_*$ implies $D_*>0$. Keep $\mathscr S$
fixed and regard $D_*$ as a quadratic in $w$ opening upward. Its derivative at
$w_*$, multiplied by $z^2$, is $2\ell z^4-2\ell z^3-\ell z^2+z^2+2z-2$. This is
affine in $\ell$, and its values at $\ell=0$ and $\ell=1$ are, with $\xi=z-1>0$,
$\xi^2+4\xi+1$ and $2\xi(\xi+2)(\xi^2+\xi+1)$. So $D_*$ is strictly increasing on
$w\ge w_*$. Put
\[
T=2\ell z^3-\ell z^2-z+2,\qquad A=2\ell z^3-3\ell z^2+3z-2,\qquad
\mathscr S_0=\frac32\Bigl(\ell^2-\frac1{z^2}\Bigr).
\]
$A$ is affine in $\ell$ with positive values $3\xi+1$ and $\xi(2\xi^2+3\xi+3)$ at
$\ell=0,1$. Substituting $w_*$ gives
\begin{equation}\label{eq:hl-Dstar}
D_*(w_*,\mathscr S_0)=\frac{(z-1)AT}{2z^4},\qquad
\delta_0=\frac1z-\ell-w_*=-\frac{(z-1)T}{(z+1)z^2}.
\end{equation}
If $T\ge0$: were $d^2\ge4b_0z$, \eqref{eq:hl-wbound} would give
$\delta_0\ge1/z-\ell-w\ge-d\ell+2\nu>0$ (using $w\ge w_*$), contradicting
\eqref{eq:hl-Dstar}. So $d^2<4b_0z$, and by \eqref{eq:hl-schw}
\[
\mathscr S-\mathscr S_0=\Bigl(2b_0z-\frac{d^2}2\Bigr)+\ell^2\Bigl(2b_0+\frac{d^2}2-d\Bigr)-\frac dz>0 .
\]
Since $z-1>0$, the coefficient $z-1$ of $\mathscr S$ in $D_*$ is positive, and
\eqref{eq:hl-Dstar} together with the monotonicity in $w$ gives $D_*(w,\mathscr S)>0$.

If $T<0$, then $z-2>\ell z^2(2z-1)>0$, hence $z>2$ and $z-2>3\ell$. From
$X=d+\kappa P>d$ we get $-dz>(z-\ell)/(1+\ell)>2$. Write \eqref{eq:hl-schw} as
\[
\mathscr S=\Bigl(2b_0z-\frac{d^2}2\Bigr)+\ell^2\Bigl(2b_0+\frac{d^2}2-d+\frac32\Bigr)-\frac dz-\frac3{2z^2}.
\]
If the first term is nonnegative, the right side is positive. If it is negative,
\eqref{eq:hl-wbound} gives $2\nu<\delta_0<1/z$, so the first term
$-2\nu^2>-1/(2z^2)$, and again $\mathscr S>0$. Since $z>2$ the coefficient of $w$
in $D_*$ is positive, and $w\ge w_*>0$ again gives $D_*>0$.

This proves the implication. Since $D_*=0$ at our point, $w<w_*$. With $m-n>0$,
\eqref{eq:hl-gamma} gives the positive sign.
\end{proof}

\begin{lemma}\label{lem:hl-Cr}
In the setting of Lemma~\ref{lem:hl-fit}, at fixed parameters,
\begin{equation}\label{eq:hl-Cr}
C_r\le0,\qquad\text{and}\qquad C_r<0\ \text{ if }\kappa\ne0 .
\end{equation}
\end{lemma}

\begin{proof}
Let $\kappa>0$. Take any model point and walk along its top from $s=0$ outward to
this point. In base level zero coordinates the slope along the way is
$j_\kappa(s,z)$, which tends to the finite top slope $z$, so the uniform
expansion in Lemma~\ref{lem:hl-det} gives $W>0$ at the beginning. Along the top
$d/ds=-D_0/\alpha$. At a first zero reached from positive values,
\eqref{eq:hl-D0W} and Lemma~\ref{lem:hl-sign} give
$dW/ds=\mathcal J(\gamma_{rr}-\sigma_0\gamma_r)/\alpha>0$, which contradicts the
left derivative at a first zero being nonpositive. Hence $W>0$. The reflection
$H(-\lambda,-\kappa,r)=-H(\lambda,\kappa,r)$ preserves $P,Q,R,S,W$ and covers
$\kappa<0$. By continuity $W\ge0$ at $\kappa=0$. Now use $C_r=-PW/\mathcal J^2$.
\end{proof}

\subsection{Fitted curvature for convex slopes}

Let $\phi$ be a branch as above. At a base level $h>0$ and a half-width $r$ of an
actual arc, let $(\lambda,\kappa)$ be the parameters of the unique model of
Lemma~\ref{lem:hl-fit} with $(H,H_r)=(M,M_r)$ at this $r$. We call it the
\emph{fitted model} and $\lambda,\kappa$ the fitted slope and curvature. Here and
below, curvature means the second derivative $\kappa$ of the model profile
$\lambda u+\kappa u^2/2$, not the geometric curvature of an orbit.

\begin{lemma}\label{lem:hl-force}
Let $\phi\in C^2$ on the open branch and $k=\phi'$. At a positive base level
$h<t$ of a top $t$, let $(\lambda,K)$ be the fitted parameters for
$(r,M,M_r)$. Keep this final curvature $K$ fixed and parametrize the actual top
from inside out by the half-width $\sigma\in(0,r]$. Put
$Z(\sigma)=Z_K(\sigma,\theta(\sigma))$ and
$E(\sigma)=k(h(\sigma))-j_K(\sigma,Z(\sigma))$. Then
\begin{gather*}
E'+a_0E=f_K,\qquad f_K=-\sigma\sech^2\theta\,\bigl[k'(h(\sigma))-K\bigr],\\
Z'=\frac E{(\Theta_K)_z},\qquad E(0^+)=0,\qquad E(r)=k(h)-\lambda,
\end{gather*}
where $a_0=(J_K)_\theta>0$ and $(\Theta_K)_z>0$. The final fit also gives
\begin{equation}\label{eq:hl-zero}
\int_0^r\frac{\sinh(2\theta(\sigma))-\sinh\bigl(2\Theta_K(\sigma,Z(r))\bigr)}\sigma\,d\sigma=0 .
\end{equation}
Consequently $f_K$ cannot have one weak sign everywhere and be strict on some
interval. If $f_K$ is first $\le0$ and then $\ge0$, each on an interval containing a
subinterval where it is strict, then $E(r)>0$; if it is first $\ge0$ and then
$\le0$, then $E(r)<0$. These statements only involve the heights $[h,t]$ of the
actual arc.
\end{lemma}

\begin{proof}
The model of Lemma~\ref{lem:hl-model} with the same angle satisfies
$h_K'=-\sigma\sech^2\theta=h'$ (here the model derivative is taken at a fixed top
label). Subtracting the two angle equations \eqref{eq:hl-angle} gives
$(\Theta_K)_zZ'=E$, so along the model slope with varying label,
$dj_K/d\sigma=Kh'+(J_K)_\theta E$, which is the stated forcing equation. The
argument at the top in the proof of Lemma~\ref{lem:hl-compare} gives $Z(0^+)=k(t)$
and $E(0^+)=0$, without monotonicity of $k'$. The model with label $Z(r)$ has the
same final width and final angle as the actual arc; by the uniqueness in
Lemmas~\ref{lem:hl-model} and~\ref{lem:hl-fit} it is the fitted model, and its
final base slope is $\lambda$. It also has $H_r=M_r$. Writing $\artanh M_r$ for both
arcs by \eqref{eq:hl-angle} and subtracting gives \eqref{eq:hl-zero}.

On $(0,r]$, \eqref{eq:hl-E} writes $E(\sigma)$ as an integral of $f_K$ against a
positive kernel; when letting $\epsilon\downarrow0$ the initial term is at most
$|E(\epsilon)|\to0$. If the forcing has one weak sign and a strict part, so does
$E$. Then $Z$ is monotone and not constant, and by $(\Theta_K)_z>0$ and
$\theta(\sigma)=\Theta_K(\sigma,Z(\sigma))$ the integrand of \eqref{eq:hl-zero} has
one weak sign and is strict on an interval, a contradiction. If the forcing is
first $\le0$ and then $\ge0$, $E$ is $\le0$ on the first part and strictly negative
after the negative forcing; on the second part, $E$ times a positive integrating
factor is nondecreasing. If $E(r)\le0$, then $E\le0$ throughout and strictly on
some interval, which again contradicts \eqref{eq:hl-zero}. Exchanging the signs
gives the other case.
\end{proof}

\begin{lemma}\label{lem:hl-baseslope}
Assume that $\phi\in C^2$ at positive levels and that $k=\phi'$ is convex. For
every positive base level $h$ and attained half-width $r$, let
$\lambda(h,r),\kappa(h,r)$ be the fitted parameters and let $t$ be the actual top.
Then
\begin{equation}\label{eq:hl-e}
e(h,r):=\lambda(h,r)-k(h)\le0,\qquad\text{and } e(h,r)<0\text{ if $k'$ is not constant on }[h,t].
\end{equation}
For concave $k$ the signs are reversed.
\end{lemma}

\begin{proof}
Let $K=\kappa(h,r)$. If $k'$ is constant on $[h,t]$, the actual arc is a shifted
quadratic model arc. Its $M_r$ is the model value as well, since the first
variation in Lemma~\ref{lem:hl-top} only uses $k$ on the arc and the endpoints.
Uniqueness of the fit gives $e=0$. Otherwise $k'(h(\sigma))$ decreases
continuously from $k'(t)$ to $k'(h)$ and is not constant. Lemma~\ref{lem:hl-force}
excludes a forcing of one sign, so $k'(h)<K<k'(t)$. The forcing is first $\le0$
and then $\ge0$, each strictly on some subinterval, and the endpoint comparison of
that lemma gives $e=-E(r)<0$. For concave $k$ reflect $\phi$; the bounds on the
curvature and the sign of the error are reversed.
\end{proof}

\begin{lemma}\label{lem:hl-transport}
Let $\phi\in C^2$ at positive levels. Then the fitted parameters are $C^1$, and the
following identities hold at every positive base level along every actual top.
Put $q=r^2-M^2$, $\alpha=r/q$, $D=\partial_h-\alpha\partial_r$ and
$e=\lambda-k(h)$. Then
\begin{equation}\label{eq:hl-fit-transport}
P\lambda_r+Q\kappa_r=0,\qquad
\begin{pmatrix}P&Q\\R&S\end{pmatrix}\begin{pmatrix}D\lambda-\kappa\\D\kappa\end{pmatrix}
=\begin{pmatrix}e\\0\end{pmatrix},\qquad D\kappa=-Ce .
\end{equation}
Let $p=\kappa_r$. Along every top,
\begin{equation}\label{eq:hl-p}
Dp=\mathcal Tp-C_re,\qquad
\mathcal T=\alpha_r+C\frac QP-\Bigl(C_\kappa-C_\lambda\frac QP\Bigr)e ,
\end{equation}
where $\alpha_r$ is computed from the actual data and the partial derivatives of
$C=R/\mathcal J$ are taken at fixed values of the other model variables and then
evaluated at the fitted values.
\end{lemma}

\begin{proof}
Lemma~\ref{lem:hl-top} gives $M\in C^2$, and Lemma~\ref{lem:hl-fit} then gives
$C^1$ parameters. Differentiating $M=H$ in $r$ at fixed base level and using
$M_r=v=H_r$ gives the first identity. By \eqref{eq:hl-top} and
\eqref{eq:hl-angle}, $DM=M/q-k$ and $Dv=-2rM(1-v^2)/q^2$. The model satisfies the
same two identities, with $D_0$ along the model top and base slope $\lambda$.
Differentiating the two fitting equations and subtracting the model from the
actual arc gives $DM-D_0H=e$ and $Dv-D_0H_r=0$, since $r,M,v$ agree at the fitted
point. This is the linear system in \eqref{eq:hl-fit-transport}, whose solution
gives $D\kappa=-Ce$.

To justify \eqref{eq:hl-p} under the $C^2$ assumption, fix a positive level $h_1$
and parametrize nearby tops by $\rho_h=-\alpha(h,\rho)$, $\rho(h_1,\beta)=\beta$.
Then $\rho_\beta>0$ and $\partial_h\rho_\beta=-\alpha_r\rho_\beta$. Write
$D\kappa=-Ce$ along this curve as an integral and differentiate in $\beta$ (the
integrand has a continuous derivative in $\rho$); this gives
$\partial_h(p\rho_\beta)=-\partial_r(Ce)\rho_\beta$. Divide by $\rho_\beta$ and use
$\lambda_r=-Qp/P$ to obtain \eqref{eq:hl-p}. The local formulas can be joined
along any compact piece of a top away from the top point and from the axis; no
joint second derivatives of $\kappa$ are needed.
\end{proof}

\begin{lemma}\label{lem:hl-kr}
Let $\phi\in C^2$ at positive levels. If $k$ is convex, then $\kappa_r\ge0$ on the
set of attained half-widths at every positive base level. If $k$ is concave, then
$\kappa_r\le0$.
\end{lemma}

\begin{proof}
Let $k$ be convex. By \eqref{eq:hl-Cr} and \eqref{eq:hl-e}, $C_re\ge0$. In the
direction of decreasing base level, the forcing in \eqref{eq:hl-p} is
nonnegative; so once $p=\kappa_r\ge0$, it stays nonnegative further out. It
remains to get the sign at the start. Choose a target positive base level $h$ and
its top $t$, and take $0<d_0<h<t<d_1<U$. For small $\epsilon>0$ let $\psi_\epsilon$
be the continuous nondecreasing function which equals $t$ on
$[t-\epsilon,t+\epsilon]$, equals the identity outside $[t-2\epsilon,t+2\epsilon]$,
and is linear on the two transition intervals. Define $\phi_\epsilon$ by
$\phi_\epsilon''=k'\circ\psi_\epsilon$, $\phi_\epsilon(h)=\phi(h)$,
$\phi_\epsilon'(h)=k(h)$. Then $\phi_\epsilon'$ is convex, $\phi_\epsilon$ is a
quadratic polynomial on a neighbourhood of the top, and $\phi_\epsilon\to\phi$ in
$C^2$ on $[d_0,d_1]$, because $k'$ is uniformly continuous there.

Consider the arcs of $\phi_\epsilon$ with the same top $t$. Take first a base level
so close to $t$ that the arc from this level to $t$, and the arcs at this level with
nearby half-widths, lie in the quadratic region; this is possible because the top
level depends continuously on the half-width. On this neighbourhood the fitted
curvature is constant, equal to $\phi_\epsilon''(t)$, so $p_\epsilon=0$. From
there we go down to $h$; all arcs used have heights in $[h,t]\subset(d_0,d_1)$.
Precisely, after the shift $\tilde u=u-d_0$, $\tilde y=y-\phi_\epsilon(d_0)$, the
profile $\phi_\epsilon(d_0+\tilde u)-\phi_\epsilon(d_0)$ on $[0,d_1-d_0)$
satisfies the hypotheses of Lemma~\ref{lem:hl-top} and has convex slope; the shift
preserves half-widths, relative midpoints and base slopes. So
Lemma~\ref{lem:hl-baseslope} and \eqref{eq:hl-p} apply to these arcs, and
integrating outward to $h$ gives $p_\epsilon(h,r_\epsilon)\ge0$, where
$r_\epsilon$ is the half-width at $h$ for the top $t$ of $\phi_\epsilon$.

Now fix the base level $h$ and let the top $\tau$ vary near $t$. Shift the ordinate
at each top, $\eta=y-\phi(\tau)$, and write $\mathcal U(0;\tau)=\tau$,
$\mathcal U_\eta=\phi(\mathcal U)-\phi(\tau)-\eta$. At fixed $\eta$ the functions
$J_1=\mathcal U_\tau$ and $J_2=\mathcal U_{\tau\tau}$ satisfy
\[
(J_1)_\eta=k(\mathcal U)J_1-k(\tau),\qquad
(J_2)_\eta=k(\mathcal U)J_2+k'(\mathcal U)J_1^2-k'(\tau),\qquad J_1(0)=1,\ J_2(0)=0 .
\]
For $\phi_\epsilon$, with $\eta=y-\phi_\epsilon(\tau)$, the same equations and
initial values hold. Extend the original arc a little beyond its two crossings of
level $h$, and choose a small closed neighbourhood of top levels so that all these
solutions have heights in a compact subinterval of $(d_0,d_1)$. Continuous
dependence shows that the approximate solutions exist on the same
$(\eta,\tau)$-rectangle and $\mathcal U_\epsilon\to\mathcal U$ uniformly. Since
the profiles converge in $C^2$, the coefficients and inhomogeneous terms of the two
linear variational equations converge uniformly, and Gronwall's inequality gives
$J_{1,\epsilon}\to J_1$ and $J_{2,\epsilon}\to J_2$ uniformly. The equation itself,
the first variational equation and $\mathcal U_{\eta\eta}=k(\mathcal U)\mathcal U_\eta-1$
give the corresponding uniform convergence of $\mathcal U_\eta$,
$\mathcal U_{\eta\tau}$ and $\mathcal U_{\eta\eta}$.

Let $\eta_-<\eta_+$ be the two roots of $\mathcal U(\eta_\pm(\tau);\tau)=h$. By
transversality $|\mathcal U_\eta|$ has a positive lower bound near each root, and
after shrinking the neighbourhood of tops this bound is uniform for both roots and
all small $\epsilon$. Choosing points on either side of each root where
$\mathcal U-h$ has opposite signs, the uniform convergence preserves these signs
for the approximations; the mean value theorem and the lower bound on the
derivative give uniform convergence of the roots. With primes denoting
$\tau$-derivatives, implicit differentiation gives
\[
\eta_\pm'=-\frac{J_1}{\mathcal U_\eta},\qquad
\eta_\pm''=-\frac{J_2+2\,\mathcal U_{\eta\tau}\eta_\pm'+\mathcal U_{\eta\eta}(\eta_\pm')^2}{\mathcal U_\eta},
\]
evaluated at the corresponding crossings. So the approximate roots and their first
and second derivatives converge to those of the original roots. Adding back
$\phi_\epsilon(\tau)$ we get the same convergence of $A_\epsilon,B_\epsilon$ as
functions of $\tau$, and hence of $w_\epsilon,m_\epsilon$ from
Lemma~\ref{lem:hl-top} together with their first two $\tau$-derivatives. At
$\tau=t$ we have $w_\tau>0$, so $r_\epsilon=w_\epsilon(h,t)\to r=w(h,t)$, and the
quotient formulas for $M_r$ and $M_{rr}$ in Lemma~\ref{lem:hl-top} applied to both
sets of data give
\[
(M_\epsilon,M_{\epsilon,r},M_{\epsilon,rr})(h,r_\epsilon)\longrightarrow(M,M_r,M_{rr})(h,r).
\]
Finally let $\mathcal K(r,M,v)$ be the curvature component of the smooth inverse in
Lemma~\ref{lem:hl-fit}. At fixed base level,
$p=\mathcal K_r+\mathcal K_MM_r+\mathcal K_vM_{rr}$, and the same holds for the
approximations. By the convergence above and the continuity of the first
derivatives of $\mathcal K$, $p(h,r)=\lim_{\epsilon\downarrow0}p_\epsilon(h,r_\epsilon)\ge0$.
The concave case follows by reflection.
\end{proof}

\begin{lemma}\label{lem:hl-kr-local}
Let $\phi\in C^2$ on the open branch and $0<d_0\le h<t\le d_1<U$. If $k$ is
convex on $[d_0,d_1]$, then $\kappa_r(h,r(h,t))\ge0$; if $k$ is concave there,
then $\kappa_r(h,r(h,t))\le0$. No convexity is assumed outside $[d_0,d_1]$.
\end{lemma}

\begin{proof}
First let $d_0<h<t<d_1$. Shift $\tilde u=u-d_0$, $\tilde y=y-\phi(d_0)$ and take
the profile $\tilde\phi(\tilde u)=\phi(d_0+\tilde u)-\phi(d_0)$ on
$[0,d_1-d_0)$. The equation keeps the form $\tilde u_{\tilde y}=\tilde\phi(\tilde
u)-\tilde y$. The top and base levels decrease by $d_0$, the endpoint ordinates by
$\phi(d_0)$, so the half-width is unchanged, and so is the midpoint relative to
the base value of the profile. Nearby half-widths at the fixed base level still
correspond to tops in this interval (Lemma~\ref{lem:hl-top}), so $M$ and $M_r$ as
functions of the half-width are the same, the fit of Lemma~\ref{lem:hl-fit} is the
same, and so is $\kappa_r$. Lemma~\ref{lem:hl-kr} applied to the shifted branch
gives the sign. If $h=d_0$ or $t=d_1$, approximate by $(h_n,t_n)\to(h,t)$ from the
inside; half-widths depend continuously on the data by Lemma~\ref{lem:hl-top}, and
$\kappa_r$ is continuous on the open set of positive base levels by
Lemma~\ref{lem:hl-transport}, so the weak sign passes to the limit.
\end{proof}

\begin{lemma}\label{lem:hl-axis}
In addition to the assumptions of Lemma~\ref{lem:hl-kr}, let
$\phi\in C([0,U))$ with $\phi(0)=0$. Let $t$ be a transversal top and $r_0$ its
half-width on the axis. If $k$ is convex, then the fitted curvature on the axis is
$C^1$ and $\kappa_r(0,r_0)\ge0$; if moreover $k$ is not affine on $(0,t)$, then
$\kappa_r(0,r_0)>0$. For concave $k$ the signs are reversed.
\end{lemma}

\begin{proof}
The local uniform second order limits of Lemma~\ref{lem:hl-top} give the axis
values of $M,M_r,M_{rr}$, and on a compact interval of axis half-widths the triple
$(M,M_r,r)$ lies in a compact subset of the domain of the fit. The smooth inverse
of Lemma~\ref{lem:hl-fit} and the chain rule give continuous limits of the
parameters and of $\lambda_r,\kappa_r$ at the axis, which are the corresponding
derivatives of the axis values. Lemma~\ref{lem:hl-kr} gives the weak sign.

If $k$ is convex and not affine, choose $h_*>0$ such that $k'$ is not constant on
$[h_*,t]$. Then $e<0$ at every $0<h\le h_*$ along this top. By
\eqref{eq:hl-fit-transport}, $D\kappa=-Ce>0$ along the top as a function of $h$,
so $\kappa$ vanishes at most once on this part. By \eqref{eq:hl-Cr}, $C_re$ is
nonnegative there, and positive except at most at one point. For
$0<h_2<h_1\le h_*$ the solution of \eqref{eq:hl-p} along the top is
\begin{equation}\label{eq:hl-p-int}
p(h_2)=e^{-\int_{h_2}^{h_1}\mathcal T}p(h_1)
+\int_{h_2}^{h_1}\exp\Bigl(-\int_{h_2}^{\varsigma}\mathcal T\Bigr)(C_re)(\varsigma)\,d\varsigma>0 .
\end{equation}
To carry this strict sign to the axis we must control the homogeneous factor. By
the secant bound in the proof of Lemma~\ref{lem:hl-potential}, the negative part
of the convex function $k$ is bounded near $0$, and
$\int_\delta^{h_2}k=\phi(h_2)-\phi(\delta)$ has a finite limit; so
$k\in L^1(0,h_2)$. On the closed end piece of this transversal top, $r>0$,
$|M|<r$ and $|v|<1$ stay in a compact subset of the open domain; $\alpha_r$ is
bounded (it only involves $r,M,v$), the fitted and model coefficients are bounded,
and $P,\mathcal J$ have positive lower bounds. Hence $|\mathcal T|\le c(1+|k(h)|)$
is integrable. Using $h_2$ as initial point and the nonnegative integral term in
\eqref{eq:hl-p-int}, we get $p(h)\ge p(h_2)\exp(-\int_0^{h_2}|\mathcal T|)>0$, with
a bound independent of $0<h<h_2$. Passing to the axis gives the strict sign. For
concave $k$ apply this to $-\phi$.
\end{proof}

\subsection{The matching difference}

On a common interval $J$ of axis half-widths let $\Delta=M_+-M_-$ and
$Q_*=\kappa_+-\kappa_-$, all evaluated on the axis. On both branches
$M_\pm'=\widehat v(r,M_\pm,\kappa_\pm)$. Integrating along the midpoint and the
curvature inside the domain of the models gives
\begin{equation}\label{eq:match-diff}
\Delta'=\mathcal A\Delta+\mathcal BQ_*,\qquad
\mathcal A=\int_0^1\widehat v_M(r,M_-+\vartheta\Delta,\kappa_+)\,d\vartheta,\quad
\mathcal B=\int_0^1\widehat v_\kappa(r,M_-,\kappa_-+\vartheta Q_*)\,d\vartheta>0 .
\end{equation}
The two branches need not have the same top level. The coefficients are
continuously differentiable by Lemmas~\ref{lem:hl-top} and~\ref{lem:hl-fit} and
\eqref{eq:hl-vhat}.

\subsection{Intercepts}

\begin{lemma}\label{lem:hl-intercept}
Let $\phi\in C^2((0,U))\cap C([0,U))$ and $k=\phi'$. Let $d\in\R$ and suppose that
$T(u)=(k(u)-d)/u$ is nondecreasing. Then along every top $t$, at every base level
$0<h<t$, the fitted parameters satisfy
\begin{equation}\label{eq:hl-b}
b(h):=\lambda(h,r)-h\kappa(h,r)-d\le0,\qquad r=r(h,t).
\end{equation}
If the top is transversal on the axis and $k(h)\to-\infty$ as $h\to0$, then
$\lambda(0,r(0,t))<d$.
\end{lemma}

\begin{proof}
We first record two facts that only use the fit. Fix $h,t$ and compare the actual
arc with the fitted quadratic arc. After the shift $z=u-h$, $Y=y-\phi(h)$, both
arcs vanish at the same endpoints $Y=M\pm r$, since the model and the actual arc
have the same $r$ and $M$. Write $p(z)=\lambda z+\kappa z^2/2$ and
$\delta(z)=\phi(h+z)-\phi(h)-p(z)$. The difference of heights $\varpi=z_a-z_p$
(actual minus model) satisfies
\begin{equation}\label{eq:hl-w}
\varpi_Y=\Bigl[\lambda+\tfrac12\kappa(z_a+z_p)\Bigr]\varpi+\delta(z_a).
\end{equation}
If $k(u)-\lambda-\kappa(u-h)$ had no zero in $(h,t)$, it would have a fixed strict
sign, and integration would give $\delta(z_a)$ one strict sign on the open arc.
Multiplying \eqref{eq:hl-w} by a positive integrating factor contradicts
$\varpi=0$ at both ends. So there is $c\in(h,t)$ with
$\lambda=k(c)-\kappa(c-h)$.

Next, $\min_{[h,t]}k'\le\kappa\le\max_{[h,t]}k'$: otherwise, taking the final
fitted curvature $K=\kappa$, the forcing of Lemma~\ref{lem:hl-force} would have one
strict sign on the open arc, a contradiction. Hence, for fixed $t$ and
$h\uparrow t$, $\kappa\to k'(t)$, and by the previous fact $\lambda\to k(t)$. In
particular
\begin{equation}\label{eq:hl-b-top}
\lim_{h\uparrow t}b(h)=k(t)-tk'(t)-d=-t^2T'(t)\le0 .
\end{equation}

Along the top use $h$ as variable and apply Lemma~\ref{lem:hl-transport}, which
needs no convexity. By \eqref{eq:hl-fit-transport}, with $e=\lambda-k(h)$,
\begin{equation}\label{eq:hl-db}
\frac{db}{dh}=D\lambda-\kappa-hD\kappa=\frac{S+hR}{\mathcal J}\,e .
\end{equation}
If $b>0$ and $e\le0$ at some point, then for $h<u\le t$, using $k(u)=d+uT(u)$,
\[
k(u)-\lambda-\kappa(u-h)=u\bigl[T(u)-T(h)\bigr]+b\Bigl(\frac uh-1\Bigr)-\frac uh\,e>0,
\]
which contradicts the existence of the point $c$ found above. So $e>0$ wherever
$b>0$, and then $db/dh>0$ since $S,R,\mathcal J>0$ (Lemma~\ref{lem:hl-fit}). If $b$
were positive somewhere, it would increase strictly as $h$ increases, so it could
not return to zero before $t$, which contradicts \eqref{eq:hl-b-top}. This proves
\eqref{eq:hl-b}, also for tops with $T'(t)=0$.

At a transversal axis end, Lemma~\ref{lem:hl-top} gives continuous extensions of
$r,M,v$ with $r>0$, $|M|<r$, $|v|<1$. By the smooth inverse of
Lemma~\ref{lem:hl-fit}, $\lambda$ and $\kappa$ have finite limits at the axis, so
$b(0)=\lambda(0,r(0,t))-d$. If $k(h)\to-\infty$, then $e>0$ on some interval
$0<h\le h_0$, and \eqref{eq:hl-db} gives $b(0)\le b(h_0/2)<b(h_0)\le0$.
\end{proof}

\section{A normalized Li\'enard equation}\label{sec:standard}

In this section we study the equation
\begin{equation}\label{eq:standard}
z'=v,\qquad v'=-g(z)+b(z)v,\qquad
g=\frac{(z-1)(z-s)(z+j)}{z^2},\qquad b=\frac{k(z-\eta)(z-\xi)}{z^2},
\end{equation}
on the half-plane $z>s$, where $0<s<1$, $j>0$, $k>0$ and $0<\eta<\xi$. The prime
denotes the derivative with respect to the time of \eqref{eq:standard}. The only
equilibrium in $z>s$ is $(1,0)$. In Section~\ref{sec:cases} the nest on the side of
the saddle is reduced to this equation, with the saddle at $z=s$.

\begin{theorem}\label{thm:W1}
If $s<\eta<1\le\xi$, then \eqref{eq:standard} has at most one periodic orbit in
$z>s$, and if it exists it is a hyperbolic repelling limit cycle.
\end{theorem}

\begin{theorem}\label{thm:W2}
If $s<\eta<\xi<1$, then \eqref{eq:standard} has at most two periodic orbits in
$z>s$.
\end{theorem}

\subsection{Li\'enard form and residues}

Let $V$ and $F$ be the primitives of $g$ and $b$ with $V(1)=F(1)=0$. With
$Y=v-F(z)$ equation \eqref{eq:standard} becomes $z'=Y+F(z)$, $Y'=-g(z)$. After
reversing time and putting $Y=-v+F(z)$ it becomes
\begin{equation}\label{eq:standard-lienard}
z'=Y-F(z),\qquad Y'=-g(z).
\end{equation}
Both changes map closed orbits to closed orbits. In the coordinate $x=z-1$ these
are systems \eqref{eq:hl-system} with primitive $-F(1+x)$ and $F(1+x)$
respectively, and the basic hypotheses of Section~\ref{sec:halforbits} hold on
$I=(s-1,\infty)$. The fields are smooth, so solutions through the equilibrium are
unique. We use the potential $V$, and on the two branches $z_-(u)<1<z_+(u)$ with
$V(z_\pm(u))=u$; $u$ decreases with $z$ on the left branch and increases on the
right branch. Write $S_z=(z-s)(z+j)$ and
\[
R=\frac bg=\frac A{z-1}-\frac B{z-s}+\frac C{z+j},\qquad
\theta=\frac{1-s}{1+j},
\]
\[
A=\frac{k(1-\eta)(1-\xi)}{(1-s)(1+j)},\qquad
B=\frac{k(\eta-s)(\xi-s)}{(1-s)(s+j)},\qquad
C=\frac{k(j+\eta)(j+\xi)}{(1+j)(s+j)} .
\]
We also use the coordinate $x=(z-s)/(z+j)$, which maps $z>s$ onto $0<x<1$ and the
equilibrium to $x=\theta$; note $dx/dz=(s+j)/(z+j)^2>0$. In this section $x$
denotes this coordinate, not $z-1$. Put
\[
\omega(x)=\frac{(x+\theta)(1-x)^3(s+jx)^2}{(1+j)(s+j)^4x^3},\qquad
-\frac{\omega'}{\omega}=\frac3{1-x}+\frac{2s}{x(s+jx)}+\frac\theta{x(x+\theta)}>0 .
\]

\subsection{Proof of Theorem~\ref{thm:W1}}

Assume $s<\eta<1\le\xi$. Then $A\le0<B,C$. We use \eqref{eq:standard-lienard}.
In the notation of Section~\ref{sec:halforbits} the branch profiles are
$\phi_\pm(u)=F(z_\pm(u))$ with slopes $p_\pm=R(z_\pm(u))$.

\emph{The case $B\ge C\theta^2$.} Let $R_*$ be the function $R$ with $A=0$ and
$B=C\theta^2$. One checks that $R_{*,x}/V_x=-C\omega(x)$. Put $K=-C\omega(\theta)$.
Since $V_x$ has the sign of $x-\theta$ and $\omega$ is decreasing,
\[
R_{*,x}-KV_x=C\bigl[\omega(\theta)-\omega(x)\bigr]V_x>0
\]
on both branches. Passing from $R_*$ to $R$ adds to $R_x$ the term
\[
\frac1{s+j}\Bigl[\frac{B-C\theta^2}{x^2}-\frac{A(s+j)^2}{(1+j)^2(x-\theta)^2}\Bigr]\ge0 .
\]
Hence $R-KV$ is strictly increasing in $z$ on both branches, which is the
hypothesis of Proposition~\ref{prop:K} for \eqref{eq:standard-lienard}. There is at
most one periodic orbit, and it is hyperbolic.

\emph{The case $B<C\theta^2$.} Put $d=R_0(1)$, where $R_0=R-A/(z-1)$, and define
$z_c$ by $dz_c=Cs/(1+j)+Bj/(1-s)$. Then
\begin{gather*}
d=\frac{C(j+s)}{(1+j)^2}+\frac{C\theta^2-B}{1-s}>0,\\
d(z_c-s)=\frac{B(j+s)}{1-s}>0,\qquad
d(1-z_c)=\frac{(1+j)(C\theta^2-B)}{1-s}>0,
\end{gather*}
so $s<z_c<1$, and
\begin{equation}\label{eq:W1-R0}
R_0-d=-d\,\frac{(z-1)(z-z_c)}{S_z}.
\end{equation}
Let $H_0(z)=V(z)/(z-1)^2$ and $\ell_V=(\log(S_zH_0))'$. We claim $\ell_V>0$ on
$z>s$. With $v_\vartheta=1+\vartheta(z-1)$ and $w(v)=(v-s)(v+j)/v^2$, the
substitution $v=v_\vartheta$ in $V(z)=\int_1^z(v-1)w(v)\,dv$ and differentiation
in $z$ give
\[
H_0(z)=\int_0^1\vartheta\,w(v_\vartheta)\,d\vartheta,\qquad
H_0'(z)=\int_0^1\vartheta^2w'(v_\vartheta)\,d\vartheta .
\]
Differentiation under the integral is allowed because for $z$ in a compact subset
of $(s,\infty)$ the points $v_\vartheta$ stay in a compact subset of
$(s,\infty)$; the first formula also gives the smooth extension of $H_0$ to $z=1$.
Since $w'/w+1/v=s/[v(v-s)]+1/(v+j)>0$ and $\vartheta/v_\vartheta\le1/z$, we get
$H_0'/H_0>-1/z$. Also $S_z'/S_z>1/z$. This proves the claim. From
\eqref{eq:W1-R0},
\begin{equation}\label{eq:W1-T}
\Bigl(\frac{R_0-d}V\Bigr)'=\frac{d\,[1-z_c+(z-z_c)(z-1)\ell_V]}{(z-1)^2S_zH_0},\qquad
\Bigl(\frac A{(z-1)V}\Bigr)'=\frac{-A\,[V+(z-1)g]}{(z-1)^2V^2}\ge0 .
\end{equation}
Hence $\bigl((R-d)/V\bigr)'>0$ for $z>1$ and for $s<z\le z_c$. Moreover $R>d$ for
$z_c<z<1$ and $R<d$ for $z>1$.

We need two facts about arcs that compare an arc with the arc of an affine
profile. Fix $a\in\R$ and write $H_a(r)=H(a,0,r)$, with $H$ as in
Lemma~\ref{lem:hl-fit}. Consider an arc of a branch at base level $h$, with
half-width $r$ and midpoint $M$, and let $w_a(y)$ be its height above the base
level. Shift the ordinate of the affine model by $m=M-H_a(r)$, so that its
endpoints coincide with those of the arc. The difference $w$ of the heights
(arc minus model) satisfies
\[
w_y=aw+\epsilon_h(w_a)-m,\qquad \epsilon_h(\varsigma)=\phi(h+\varsigma)-\phi(h)-a\varsigma .
\]
Multiplying by $e^{-ay}$ and integrating between the endpoints shows that $m$ is
a weighted average, with positive weights, of $\epsilon_h(w_a)$ over the arc. In
particular, if $\phi'<a$ at all heights of the open arc, then $M<H_a(r)$. Second,
along a top, at every positive base level where $M=H_a(r)$, the affine model
satisfies $H_a'(r)(-r/q)=M/q-a$, and by \eqref{eq:hl-top}
\begin{equation}\label{eq:W1-affine}
D\bigl[M-H_a(r)\bigr]=a-\phi'(h)\qquad\text{at points with }M=H_a(r).
\end{equation}

\begin{lemma}\label{lem:W1-intercept}
Let $\phi$ be a branch profile as in Lemma~\ref{lem:hl-intercept}, write
$p=\phi'$, and let $a\in\R$. Assume that $T(u)=(p(u)-a)/u$ is negative near $0$
and that $T'(u)>0$ at every $u$ with $T(u)\ge0$. Let $t$ be a transversal top with
$M(0)>H_a(r(0))$ on the axis. Then the fitted slope on the axis satisfies
$\lambda(0)\le a$. If moreover $p(u)\to-\infty$ as $u\to0$, or
$p(u)=a-c\sqrt u+O(u)$ with $c>0$, then $\lambda(0)<a$.
\end{lemma}

\begin{proof}
By the averaging formula on the axis there is a height $\varsigma>0$ with
$\phi(\varsigma)>a\varsigma$, so $p(u)>a$ for some $0<u<t$. Since $T<0$ near $0$
and $T'>0$ wherever $T\ge0$, there is a unique $0<h_*<t$ with $T(h_*)=0$; $T$ is
strictly increasing on $[h_*,t]$ and $p<a$ on $(0,h_*)$. By the transversal axis
limits of Lemma~\ref{lem:hl-top} and the continuity of $H_a$, the function
$M-H_a(r)$ along this top is continuous up to $h=0$, so it is positive near the
axis. If it vanished for the first time, going up, at some $0<h<h_*$, its left
derivative there would be nonpositive, while \eqref{eq:W1-affine} gives
$a-p(h)>0$. Hence $M>H_a(r)$ for all $0<h<h_*$.

Put $\mathcal I=\lambda-h\kappa-a$. By \eqref{eq:hl-fit-transport},
\[
D\mathcal I=\frac{S+hR}{\mathcal J}\,e,\qquad e=\lambda-p(h),\qquad
\lim_{h\uparrow t}\mathcal I=-t^2T'(t)<0,
\]
where the limit was computed in the proof of Lemma~\ref{lem:hl-intercept}. Let
$\mathcal I=0$ at some $h_*\le h<t$. Then $\kappa>T(h)$: otherwise, for
$h<u\le t$, $p(u)=a+uT(u)>a+u\kappa=\lambda+(u-h)\kappa$, so the shifted profile
is strictly above the fitted quadratic profile at all positive heights, while the
two arcs have the same endpoints; this contradicts \eqref{eq:hl-w}. Hence
$e=h[\kappa-T(h)]>0$. Let $\mathcal I=0$ at some $0<h<h_*$. If $\kappa\le0$, then
$\lambda=a+h\kappa\le a$, and since $H$ is strictly increasing in both parameters,
$M\le H_a(r)$, which contradicts the previous paragraph. So $\kappa>0$, and with
$p(h)<a$ we get $e>0$. Thus $D\mathcal I>0$ at every zero of $\mathcal I$ in
$(0,t)$. Since $\mathcal I<0$ near the top, $\mathcal I<0$ on $(0,t)$, and the
axis limit gives $\lambda(0)\le a$.

If $p\to-\infty$, the finite axis fit gives $e>0$ near the axis, so $\mathcal I$
is strictly increasing there, and $\mathcal I(0)<0$. In the square root case,
suppose $\lambda(0)=a$. Then $p,\lambda,\kappa$ are bounded near the axis, and
transversality and $\mathcal J>0$ make $D\lambda$ bounded, so
$\lambda(h)=a+O(h)$. Then $e=c\sqrt h+O(h)>0$ near the axis, and the same
argument gives $\mathcal I(0)<0$, a contradiction.
\end{proof}

We return to the case $B<C\theta^2$. Let $r$ be a matching axis half-width, that
is, a zero of $\Delta$ in Lemma~\ref{lem:hl-match}.

\emph{Right branch.} Here $p_+<d$, so the affine comparison gives
$M_+<H_d(r)$. The function $T_+=(p_+-d)/u=(R-d)/V$ is strictly increasing in $u$
by \eqref{eq:W1-T}, so Lemma~\ref{lem:hl-intercept} gives
$\mathcal I_+:=\lambda_+-h\kappa_+-d\le0$ at positive levels. If $A<0$, then $p_+\to-\infty$ at
the axis and Lemma~\ref{lem:hl-intercept} gives $\lambda_+(0)<d$. If $A=0$, then
by \eqref{eq:W1-R0}
\[
R_0'(1)=-\frac{d(1-z_c)}{S_1}<0,\qquad
z_\pm(u)=1\pm\sqrt{2u/g'(1)}+O(u),\qquad g'(1)=(1-s)(1+j)>0 .
\]
So $p_+=d-c\sqrt u+O(u)$ with $c=-R_0'(1)\sqrt{2/g'(1)}>0$. Suppose
$\lambda_+(0)=d$. By the end of the proof of Lemma~\ref{lem:hl-intercept} the axis
fit is finite and lies inside the domain of the models; $p_+$ is bounded, so
\eqref{eq:hl-fit-transport} gives a bounded $D\lambda_+$, hence
$\lambda_+(h)=d+O(h)$. Then $e=\lambda_+-p_+(h)=c\sqrt h+O(h)>0$ near the axis.
By \eqref{eq:hl-db}, $D\mathcal I_+>0$ near the axis, so
$\mathcal I_+(0)<\mathcal I_+(h)\le0$, contradicting
$\mathcal I_+(0)=\lambda_+(0)-d=0$. So $\lambda_+(0)<d$ in all cases.

\emph{Left branch.} Reflect: $\widehat\phi=-\phi_-$ and $a=-d$. The reflection
changes the signs of $M,\lambda,\kappa$. At the matching point $M_-=M_+$, so
$\widehat M=-M_+>H_{-d}(r)$. Here $\widehat T=(d-R(z_-))/u$. Near the axis
$\widehat p=-R(z_-)$ tends to $-\infty$ if $A<0$, and equals $-d-c\sqrt u+O(u)$
if $A=0$; in both cases $\widehat T<0$ near $0$, because $R>d$ on $(z_c,1)$. If
$\widehat T\ge0$, then $R\le d$, which forces $z_-\le z_c$; there
\eqref{eq:W1-T} gives $\widehat T_u=-\bigl[((R-d)/V)'\bigr]/g>0$, since $g<0$ on
the left branch. So Lemma~\ref{lem:W1-intercept} applies and gives
$\widehat\lambda(0)<-d$, that is, $\lambda_-(0)>d$.

\emph{Conclusion.} At every matching point $\lambda_+<d<\lambda_-$. Since
$H_\lambda,H_\kappa>0$ and the two midpoints are equal, $\kappa_+>\kappa_-$. At
fixed half-width and midpoint the model value of $H_r$ is strictly increasing in
$\kappa$ by \eqref{eq:hl-vhat}, so $v_+-v_-=\Delta'(r)>0$. Every zero of $\Delta$
on the interval of common transversal half-widths is an upward crossing, so there
is at most one. Since $|v_\pm|<1$, the return map of \eqref{eq:standard-lienard}
satisfies
\[
1-\Pi'=\frac{2(v_+-v_-)}{(1+v_+)(1-v_-)}>0,\qquad
\Pi'=\frac{(1-v_+)(1+v_-)}{(1+v_+)(1-v_-)}>0,
\]
so the periodic orbit, if it exists, is hyperbolic and attracting for
\eqref{eq:standard-lienard}. Reversing time inverts the return map, so for
\eqref{eq:standard} the derivative of the return map at the fixed point is
$1/\Pi'>1$, and the orbit is hyperbolic and repelling. This proves
Theorem~\ref{thm:W1}.

\subsection{A criterion with conditional curvature}

For the two branches of a Li\'enard system as in Section~\ref{sec:halforbits}
write $k_\pm=\phi_\pm'$ and $q_\pm=k_\pm'$, derivatives with respect to the
potential.

\begin{proposition}\label{prop:cond-curv}
Let the branch profiles be smooth on the open branches and continuous up to the
axis, and let solutions through the equilibrium be unique. Assume that
$q_+>0$ and $q_+'<0$ on the right branch, and that $q_-'>0$ at every point of the
left branch where $q_-\ge0$. Then the system has at most two periodic orbits.
\end{proposition}

\begin{proof}
Along every actual top $t$ we lower the base level $h$ and record the half-width
$r$, the midpoint $M$ and $M_r$ at fixed base level. Lemmas~\ref{lem:hl-top}
and~\ref{lem:hl-fit} give the unique fitted quadratic model with the same
$(r,M,M_r)$, and the fitted data and $K_r$ have continuous limits at transversal
axis endpoints. Here $K$ denotes the fitted curvature, which varies with the arc.
The two branches are compared on the open interval of common half-widths.

\emph{Step 1.} On the right branch $k_+$ is strictly concave. The strict bounds in
the proof of Lemma~\ref{lem:hl-baseslope} give $q_+(t)<K<q_+(h)$ at every positive
base level. Letting $h\downarrow0$ along a fixed top we get $K_+\ge q_+(t)>0$ on
the axis, and Lemma~\ref{lem:hl-axis} (strict, non-affine case) gives
$\partial_rK_+<0$ on the axis.

\emph{Step 2.} On the left branch take any arc at a positive base level whose
fitted curvature $K$ is positive, and keep this $K$ fixed while comparing. Every
zero of $q_--K$, as a function of $u$, is a strict upward crossing, because there
$q_-=K>0$ and $q_-'>0$. The forcing of Lemma~\ref{lem:hl-force} cannot vanish
identically (then $q_-=K$ on an interval, contradicting $q_-'>0$), and it cannot
have one sign, by \eqref{eq:hl-zero}. Hence $q_--K$ has exactly one zero in
$(h,t)$ and has opposite strict signs on its two sides; in particular
$q_-(t)>K$. Going outward from the top, $h(\sigma)$ decreases, so the forcing
$f_K=-\sigma\sech^2\theta\,(q_--K)$ is first negative and then positive. The
endpoint comparison of Lemma~\ref{lem:hl-force} gives $E(r)>0$. So, on every left
arc at a positive base level with positive fitted curvature, the fitting error
$e_{\rm fit}:=\lambda-k_-(h)$ is negative.

\emph{Step 3.} Fix an actual left top whose axis endpoint has $K_-(0,r_0)>0$, and
let $K$ now be the fitted curvature at each base level along this top. Write
$D_h$ for the derivative in the upward direction of the base level. By
\eqref{eq:hl-fit-transport}, $D_hK=-C_{\rm fit}e_{\rm fit}$ with
$C_{\rm fit}=R/\mathcal J>0$. By continuity $K>0$ near the axis, and by Step~2, $K$
increases strictly as long as it is positive; so $K>0$ all the way up to the top.
Step~2 also gives $q_-(t)>0$, so $q_->0$ and $q_-'>0$ in an open neighbourhood of
the top, that is, $k_-$ is convex there. Choose $d_0<h_1<t<d_1$ in this
neighbourhood. Along this top write $p(h)=\partial_rK(h,r(h,t))$.
Lemma~\ref{lem:hl-kr-local} gives $p(h_1)\ge0$. By \eqref{eq:hl-p}, which needs
no convexity,
\[
D_hp=\mathcal Tp-(C_{\rm fit})_r\,e_{\rm fit}
\]
along the top, and Lemma~\ref{lem:hl-Cr} gives $(C_{\rm fit})_r\le0$. So in the
direction of decreasing base level the forcing $(C_{\rm fit})_re_{\rm fit}$ is
nonnegative, and $p(h)\ge0$ for every $0<h<h_1$. Passing to the axis by
Lemmas~\ref{lem:hl-top} and~\ref{lem:hl-fit} gives $\partial_rK_-(0,r_0)\ge0$. We
only need this at half-widths where the axis fitted curvature is positive.

\emph{Step 4.} On the common interval put $Q_*=K_+-K_-$ and
$\mathcal D=M_+-M_-$, both on the axis. At a zero of $Q_*$ the two curvatures are
equal and positive (Step~1), so Steps~1 and~3 give $Q_*'<0$. Hence $Q_*$ has at
most one zero, where it changes from positive to negative; it may also have no
zero and keep one sign. By
\eqref{eq:match-diff}, $\mathcal D'=\mathcal A\mathcal D+\mathcal BQ_*$ with
$\mathcal B>0$; this identity only uses the derivatives of the model in $M$ and
$K$. With $\mu(r)=\exp\bigl(-\int^r\mathcal A\bigr)>0$ we get
$(\mu\mathcal D)'=\mu\mathcal BQ_*$, which has the sign of $Q_*$. So
$\mu\mathcal D$ is strictly increasing where $Q_*>0$ and strictly decreasing
where $Q_*<0$; one of these two parts of the interval may be empty. Hence
$\mathcal D$ has at most two zeros, and if it has two, both are simple. A zero
that is not simple is a zero of $Q_*$, hence the maximum point of
$\mu\mathcal D$; it is then the only zero of $\mathcal D$, and it is a double
zero, since $\mathcal D''=\mathcal BQ_*'<0$ there. By
Lemma~\ref{lem:hl-match} these zeros correspond to the periodic orbits. The tops
used on the two sides are the actual tops of the respective arcs and may be at
different potential levels.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:W2}}

Assume $s<\eta<\xi<1$. Then $A,B,C>0$. We use \eqref{eq:standard} in the
direction of the original time, with Li\'enard primitive $-F$. Put
\[
\delta=C\theta^2-B,\qquad \rho_A=A\Bigl(\frac{s+j}{1+j}\Bigr)^2>0,
\]
and, with $h=V$ the potential, $Q_V(x)=-dR/dh$. Differentiating and factoring
gives
\begin{equation}\label{eq:W2-QV}
Q_V(x)=\omega(x)T_V(x),\qquad
T_V(x)=C+\frac\delta{x^2-\theta^2}+\frac{\rho_Ax^2}{(x-\theta)^3(x+\theta)},
\end{equation}
and
\begin{equation}\label{eq:W2-TV}
-T_V'=\frac{2x\delta}{(x^2-\theta^2)^2}+\frac{2x\rho_A(x^2+x\theta+\theta^2)}{(x-\theta)^4(x+\theta)^2},
\end{equation}
where the prime denotes $d/dx$. These formulas are used on the open branches
$x\ne\theta$ only.

\emph{The case $B<C\theta^2$.} Then $\delta>0$, and on both open branches
$T_V'<0$, $\omega>0$ and $\omega'<0$. On the right branch ($x>\theta$) we have
$T_V>0$, so $Q_V>0$ and $Q_V'<0$. On the left branch, at every point with
$Q_V\ge0$ we have $T_V\ge0$, so $Q_V'=\omega'T_V+\omega T_V'<0$, also when
$T_V=0$.

In the original time the branch profiles are $\phi_\pm(h)=-F(z_\pm(h))$, so
$\phi_\pm'=-R(z_\pm)$ and $q_\pm=\phi_\pm''=Q_V(x(z_\pm(h)))$. Since $x$ increases
with $h$ on the right branch and decreases on the left branch, the inequalities
above give
\[
q_+>0,\qquad (q_+)_h<0,\qquad q_-\ge0\ \Longrightarrow\ (q_-)_h>0 .
\]
Proposition~\ref{prop:cond-curv} gives at most two periodic orbits.

\begin{remark}\label{rem:nonconvex}
The left slope $k_-$ is not convex on the whole branch in general. For
$(s,j,k,\eta,\xi)=(1/20,1/20,1,3/50,99/100)$ we have
$\delta=3488081/4398975>0$, and at $x=3/5<\theta=19/21$,
$Q_V=-23489/1350$ and $Q_V'=175619/2880>0$. Since $V_x<0$ there,
$(q_-)_h=Q_V'/V_x<0$. This is why Proposition~\ref{prop:cond-curv} only uses the
sign of $q_-'$ where $q_-\ge0$.
\end{remark}

\emph{The case $B\ge C\theta^2$: no periodic orbit.} Fix $s,j,C$ and let
\[
R_*=-\frac{C\theta^2}{z-s}+\frac C{z+j},
\]
which is regular at $z=1$. By \eqref{eq:W2-QV}, $-dR_*/dh=C\omega(x)$, which also
extends continuously to $x=\theta$. For a potential level $0<h<V(s)$ let $L<1<U$
be the two points with $V(L)=V(U)=h$, and $x_L<\theta<x_U$ their coordinates.
Then
\[
\frac d{dh}\bigl\{R_*(U)-R_*(L)\bigr\}=C\bigl[\omega(x_L)-\omega(x_U)\bigr]>0,
\]
and the difference tends to $0$ as $h\downarrow0$, so it is positive. Passing to
the actual residues adds
\[
A\,\frac{U-L}{(U-1)(1-L)}+(B-C\theta^2)\,\frac{U-L}{(L-s)(U-s)}>0
\]
to the difference. Since $dF(z_\pm(h))/dh=R(z_\pm(h))$, integrating from $0$ to
$h$ gives $F(U)>F(L)$; near $h=0$ the terms of order $h^{-1/2}$ coming from the
residue at $z=1$ are integrable because $g'(1)=(1-s)(1+j)>0$. This includes the
case $B=C\theta^2$.

Now use \eqref{eq:standard-lienard}. If there were a closed orbit, its two arms
would join at the same two points $Y_-<0<Y_+$ on the line $z=1$. Inside
$(Y_-,Y_+)$ write the two arms as positive potential levels $h_R(Y)$ and
$h_L(Y)$. Each arm satisfies $dh/dY=F(z(h))-Y$. At an interior point where
$h_R=h_L$ we have $(h_R-h_L)'=F(U)-F(L)>0$. Near the two ends, $b(1)>0$ gives
$F>0$ on the right arm and $F<0$ on the left arm, so $(h_R-h_L)'>0$ there as well,
even where the two levels differ. Hence $h_R-h_L$ is positive just after $Y_-$ and
negative just before $Y_+$, so it has an interior zero with nonpositive
derivative, a contradiction. This proves Theorem~\ref{thm:W2}.

\section{Proof of Theorem~\ref{thm:main}}\label{sec:cases}

By Section~\ref{sec:reduction} we may assume the standing assumptions: system
\eqref{eq:PQ} with $q>0$, $|c|<2$ and equilibria at heights $0<S<B$. By
Lemma~\ref{lem:geometry} there are at most two nests and every periodic orbit
belongs to exactly one of them. We show that, for every choice of the parameters,
either each nest contains at most one periodic orbit, or one nest is empty and
the other contains at most two. We divide the parameters into the twelve cases of
Table~\ref{tab:cases}; Section~\ref{subsec:exhaust} shows that every parameter
value belongs to exactly one case.

\subsection{The standard coordinates for \texorpdfstring{$0<d<B$, $dE\ne0$}{0<d<B, dE≠0}}

Assume $0<d<B$ and $dE\ne0$, so that $d\ne S$ by \eqref{eq:qE}. The antisaddles at
heights $0$ and $B$ lie on different sides of the line $y=d$. We call the side
that contains the saddle the \emph{saddle side} and the other one the
\emph{opposite side}. Let $\sigma=\sgn(S-d)$, so that the saddle side is
$\sigma(y-d)>0$, and on it put $\mathsf A=\sigma(y-d)>0$. Define
$\ell,h,r>0$ as the distances from the line to the saddle, to the antisaddle on
the saddle side and to the antisaddle on the opposite side:
\[
\begin{array}{lcccc}
\toprule
 & \sigma & \ell & h & r\\
\midrule
0<d<S & +1 & S-d & B-d & d\\
S<d<B & -1 & d-S & d & B-d\\
\bottomrule
\end{array}
\]
Put $w_0=-\sigma dE$ and $k=\sigma c$. In both rows \eqref{eq:qE} gives
$qw_0=r\ell h>0$ and $0<\ell<h$. In the coordinates \eqref{eq:G} on the saddle
side ($u=\log\mathsf A$),
\[
g=\frac{(\mathsf A-h)(\mathsf A-\ell)(\mathsf A+r)}{\mathsf A},\qquad
\beta=k\mathsf A-q+\frac{w_0}{\mathsf A}.
\]
On the opposite side, with $Z=|y-d|$, the gain is
$\beta=-kZ-q-w_0/Z$. If $k\ge0$ this is negative, and Lemma~\ref{lem:dulac} with
$J=0$ shows that \emph{the opposite nest is empty whenever $k\ge0$}.

On the saddle side the orbits of the nest lie in $\mathsf A>\ell$ by
Lemma~\ref{lem:geometry}. Put
\[
z=\frac{\mathsf A}h,\quad v=\frac{\dot{\mathsf A}}{h\mathsf A},\quad d\tau=\mathsf A\,dt,\quad
s=\frac\ell h,\quad j=\frac rh,\quad m=\frac qh,\quad w=\frac{w_0}{h^2}.
\]
Then $0<s<1$, $j,m,w>0$, $mw=sj$, and on $z>s$
\begin{equation}\label{eq:saddle-side}
\frac{dz}{d\tau}=v,\qquad \frac{dv}{d\tau}=-g_1+b_1v,\qquad
g_1=\frac{(z-1)(z-s)(z+j)}{z^2},\quad b_1=\frac{n(z)}{z^2},\quad n=kz^2-mz+w.
\end{equation}
If $k>0$ and $\delta:=m^2-4kw>0$, we write $n=k(z-\eta)(z-\xi)$; then
$0<\eta<\xi$ since $m/k>0$ and $w/k>0$. In this case \eqref{eq:saddle-side} is
equation \eqref{eq:standard}.

\begin{table}[ht]
\centering
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{rll}
\toprule
Case & Conditions & Opposite nest; saddle-side nest\\
\midrule
1 & $k>0$, $\delta\le0$ & empty; empty\\
2 & $k>0$, $\delta>0$, $\xi\le s$ & empty; empty\\
3 & $k>0$, $\delta>0$, $\eta\le s<\xi$ & empty; $\le1$ (Lemma~\ref{lem:oneroot})\\
4 & $k>0$, $\delta>0$, $s<\eta$, $1\le\eta$ & empty; empty\\
5 & $k>0$, $\delta>0$, $s<\eta<\xi<1$ & empty; $\le2$ (Theorem~\ref{thm:W2})\\
6 & $k>0$, $\delta>0$, $s<\eta<1\le\xi$ & empty; $\le1$ (Theorem~\ref{thm:W1})\\
7 & $k=0$ & empty; $\le1$ (Lemma~\ref{lem:oneroot})\\
8 & $k<0$, $H_+>0$ & $\le1$; $\le1$ (Lemma~\ref{lem:branch8})\\
9 & $k<0$, $H_+\le0$, $T_B>0$ & $\le1$ (Lemma~\ref{lem:branch9}); empty\\
10 & $k<0$, $H_+\le0$, $T_B\le0$ & empty (Prop.~\ref{prop:nonpos-trace}); empty\\
11 & $d\in\{0,S,B\}$ & each nest $\le1$\\
12 & $d<0$ or $d>B$ & each nest $\le1$\\
\bottomrule
\end{tabular}
\caption{The twelve cases. In cases 1--10 we assume $0<d<B$ and $dE\ne0$; all
other conditions of each case are written in its row. In cases 8--10 the
quantities $H_+$ and $T_B$ are computed in the normal form of
Section~\ref{subsec:normal}; there the lower nest is the saddle-side nest and the
upper nest is the opposite nest.}
\label{tab:cases}
\end{table}

\subsection{Cases 1--7}

In all these cases $k\ge0$, so the opposite nest is empty. It remains to bound
the saddle-side nest, using \eqref{eq:saddle-side}, to which the lemmas of
Section~\ref{sec:tools} apply with $z$ in place of $u$.

\emph{Cases 1 and 2.} We have $4kn=(2kz-m)^2-\delta$. In case~1 this is
nonnegative and vanishes at most at one point. In case~2 both factors of
$n=k(z-\eta)(z-\xi)$ are positive on $z>s$. In both cases $b_1\ge0$ and $b_1$
vanishes at most at one point, so Lemma~\ref{lem:dulac} with $J=0$ shows that
the nest is empty.

\emph{Case 3.} Apply Lemma~\ref{lem:oneroot} to \eqref{eq:saddle-side} with
\[
C=\frac{k(z-\eta)}{z^2},\quad z_f=1,\quad \zeta=\xi,\quad W=\frac{(z-s)(z+j)}{k(z-\eta)}.
\]
Since $z>s\ge\eta$, $C>0$ and $W>0$. The ratio $(z-s)/(z-\eta)$ is positive with
derivative $(s-\eta)/(z-\eta)^2\ge0$, and $z+j$ is positive and strictly
increasing, so $W'>0$. When $s=\eta$ the ratio is $1$ and no pole occurs in $z>s$.

\emph{Case 4.} Keep $v$, put $u=\log z$, and multiply the resulting vector field
by $z>0$ (a change of time). The restoring force
becomes $g=zg_1$ and the gain $\beta=zb_1=kz-m+w/z$. Since $\eta\ge1$ and
$\xi>\eta$, we have $w=k\eta\xi\ge k$; put $t=(w-k)/[(1-s)(1+j)]\ge0$ and take the
constant $J=t$ in Lemma~\ref{lem:dulac}. Then
\[
\beta+tg=\beta(1)+(z-1)U(z),\qquad U(z)=k-\frac wz+t\Bigl(1-\frac sz\Bigr)(z+j).
\]
Here $\beta(1)=n(1)=k(1-\eta)(1-\xi)\ge0$, $U(1)=0$ and
$U'=w/z^2+t(1+sj/z^2)>0$. So $\beta+tg>0$ for $z\ne1$, and the nest is empty; this
includes $\eta=1$.

\emph{Cases 5 and 6.} The saddle-side equation is \eqref{eq:standard} on $z>s$ with
$s<\eta<\xi<1$ or $s<\eta<1\le\xi$, and Theorems~\ref{thm:W2} and~\ref{thm:W1}
apply. They count all periodic orbits in $z>s$. Within the subcase $s<\eta<1$,
the equality $\xi=1$ is included in case~6.

\emph{Case 7.} Return to $u=\log\mathsf A$. With $k=0$ the gain is
$\beta=-q(\mathsf A-w_0/q)/\mathsf A$, and Lemma~\ref{lem:oneroot} applies with
$\epsilon=-1$ and
\[
C=\frac q{\mathsf A},\quad \zeta=\frac{w_0}q,\quad z_f=h,\quad
W=\frac{(\mathsf A-\ell)(\mathsf A+r)}q,
\]
using $z=\mathsf A>\ell$ as the variable. Both factors of $W$ are positive and
increasing.

\subsection{Cases 8--10}

Here $0<d<B$, $d\ne S$ and $k=\sgn(S-d)c<0$, which is the setting of
Section~\ref{sec:transport}. In the normal form of Section~\ref{subsec:normal}
the saddle is below the line, so the lower nest is the saddle-side nest and the
upper nest is the opposite nest. The normal form has $q=1$; its quantities
$d$, $a$, $h$ equal $h/q$, $\ell/q$, $r/q$ in terms of the distances defined
above, and its coefficient $c$ equals $|c|$ for the original system.
Case~8 is Lemma~\ref{lem:branch8}. In cases~9 and~10 the lower nest is empty by
Lemma~\ref{lem:lower-empty}; the upper nest has at most one orbit in case~9 by
Lemma~\ref{lem:branch9} and is empty in case~10 by
Proposition~\ref{prop:nonpos-trace}.

\subsection{Case 11: \texorpdfstring{$dE=0$}{dE=0}}

By \eqref{eq:qE}, $dE=0$ exactly when $d\in\{0,S,B\}$, and then the line $y=d$ is
invariant. An antisaddle on the line is not surrounded by any periodic orbit,
because periodic orbits lie in open half-planes, and a half-plane without an
antisaddle contains no periodic orbit. On a side $\sigma(y-d)>0$ put
$z=\sigma(y-d)>0$ and $k=\sigma c$. Cancelling the factor $y-d$ in \eqref{eq:G}
gives the restoring force $g=(z-z_f)(z-z_o)$ and the gain $\beta=kz-q$, with the
following values for all sides that contain an antisaddle:
\[
\begin{array}{cccc}
\toprule
d & \sigma & z_f & z_o\\
\midrule
0 & + & B & S\\
S & + & B-S & -S\\
S & - & S & S-B\\
B & - & B & B-S\\
\bottomrule
\end{array}
\]
In each row $z_f>\max(0,z_o)$, and by Lemma~\ref{lem:geometry} the nest lies in
$z>\max(0,z_o)$. If $k\le0$, then $\beta<0$ and Lemma~\ref{lem:dulac} shows that
the nest is empty. If $k>0$, Lemma~\ref{lem:oneroot} applies with $C=k$,
$W=(z-z_o)/k$ and $\zeta=q/k$, since $W>0$ and $W_z=1/k>0$. So each nest has at
most one periodic orbit.

\subsection{Case 12: \texorpdfstring{$d<0$ or $d>B$}{d<0 or d>B}}

If $d<0$, apply the change $(x,y)\mapsto(x-x_B/q,\ B-y)$ with $x_B=B(b+B)$ from
Section~\ref{subsec:normal} (without the scaling); it maps $d$ to $B-d>B$ and $c$ to
$-c$, and keeps the standing assumptions. So we may assume $d>B$. Then the
half-plane $y>d$ contains no equilibrium. Below the line put $z=d-y$,
$u=\log z$, $b_0=d-B$ and $a=d-S$, so $0<b_0<a<d$. By \eqref{eq:G},
\[
zg=(z-d)(z-a)(z-b_0),\qquad \beta=-cz-q+\frac{dE}z,\qquad dE<0 .
\]
The two nests lie in the strips $z>a$ (around height $0$) and $0<z<a$ (around
height $B$). If $c\ge0$, then $\beta<0$ and both nests are empty by
Lemma~\ref{lem:dulac}. Let $c<0$ and $k=-c>0$. Then
$z\beta=k(z+\nu)(z-\xi)$ with $\nu,\xi>0$, because the product of the roots is
$dE/k<0$. Put $C=k(z+\nu)/z$, so $\beta=C(z-\xi)$.

On the outer strip $z>a$, Lemma~\ref{lem:oneroot} applies with $z_f=d$,
$\zeta=\xi$ and $W=(z-a)(z-b_0)/[k(z+\nu)]$: the factor $(z-a)/(z+\nu)$ has
derivative $(a+\nu)/(z+\nu)^2>0$ and $z-b_0$ is positive and increasing.

On the inner strip $0<z<a$ write $g=CW_i(z-b_0)$ with
$W_i=(d-z)(a-z)/[k(z+\nu)]>0$; here $W_i'<0$. Put $U=-u$ and reverse time, keeping
the velocity variable. This gives restoring force $-g$ and gain $-\beta$ in the
variable $U$. With $Z=e^U=1/z>1/a$,
\[
-\beta=(\xi zC)\Bigl(Z-\frac1\xi\Bigr),\qquad
-g=(\xi zC)\,\frac{b_0W_i}\xi\Bigl(Z-\frac1{b_0}\Bigr).
\]
The new weight $b_0W_i/\xi$ is positive and strictly increasing in $Z$, and
$1/b_0>1/a$, so Lemma~\ref{lem:oneroot} applies again. Each nest has at most one
periodic orbit.

\subsection{The cases are exhaustive and disjoint}\label{subsec:exhaust}

The heights $0<S<B$ divide the possible positions of $d$ into four open intervals
and three points. The three points form case~11 and the two outer intervals form
case~12. On the two inner intervals ($dE\ne0$) we first split by the sign of $k$.
For $k<0$ we split by the sign of $H_+$, and if $H_+\le0$ by the sign of $T_B$;
these are cases 8, 9, 10. For $k=0$ we have case~7. For $k>0$ we split off
$\delta\le0$ (case~1); otherwise we compare $s$ with $\xi$ and $\eta$ (cases 2
and~3 and the remaining possibility $s<\eta$), and only when $s<\eta$ we compare
$1$ with $\eta$ and $\xi$ (cases 4, 5, 6). Every equality is assigned to exactly
one case. The script of Appendix~\ref{app:checks} also enumerates all order types
of these comparisons and confirms that each falls into exactly one case.

\subsection{Conclusion}

In every case except case~5 each nest contains at most one periodic orbit, and
there are at most two nests. In case~5 the opposite nest is empty and the
saddle-side nest contains at most two periodic orbits. Hence system
\eqref{eq:PQ} has at most two periodic orbits under the standing assumptions,
and in particular at most two limit cycles. Together with the reduction in
Section~\ref{sec:reduction}, this proves Theorem~\ref{thm:main}.

\appendix
\section{The algebraic checks}\label{app:checks}

The algebraic steps listed below (identities between rational functions,
factorizations and sign statements for explicit polynomials) were checked with a
Python script, \texttt{verify.py}, provided as an ancillary file. The script uses
SymPy with exact rational arithmetic. It uses no floating point numbers and no
decision procedure such as an SMT solver. It runs in about one minute. The
script checks algebraic reductions only; the analytic hypotheses, the
asymptotic expansions and the limiting arguments are proved in the text.

The script uses two kinds of checks. An \emph{identity} $X=Y$ is checked by
verifying that $X-Y$ cancels to $0$ as a rational function. A \emph{positivity}
statement for a rational function on an open set is checked by writing the set as
the image of a positive orthant under an explicit substitution (for example
$B=S+\gamma$ with $\gamma>0$), and verifying that after cancellation the
numerator and the denominator are nonzero polynomials with nonnegative
coefficients. Each statement checked in this way is also justified in the
text.

The checks are grouped as follows.
\begin{enumerate}
\item \emph{Section~\ref{sec:reduction}.} The elimination identity
  \eqref{eq:cubic}, the identity \eqref{eq:qE}, the Jacobian determinants at the
  three equilibria and their signs, the form \eqref{eq:G}, the change of
  coordinates $(x,y)\mapsto(x-x_B/q,B-y)$ and its effect on the coefficients.
\item \emph{Section~\ref{sec:tools}.} Formula \eqref{eq:dulac}; the identities
  $A_x=-gA/\Delta$, $\tau_x=-fA$, $\Delta=A^2/4-\tau^2/A^2$ in the proof of
  Lemma~\ref{lem:oneroot}, the monotonicity of $\Delta$ in $A$, the limit
  $A^3/\tau\to12h(X)$, the sign of $h_z$, and the second order expansion of
  $\tau$ at $x_0$; in Lemma~\ref{lem:zhang}, the divergence, the derivative of
  $\mathcal H$, the two 1-forms and their area densities, the behaviour under
  the reflection, the determinant of the parametrization of the strip between two
  return arcs, and the formula for $\Pi_\xi'$.
\item \emph{Section~\ref{sec:transport}.} The normal form and the formulas for
  $b$, $e$, $E$; equation \eqref{eq:normal-lienard} and the traces;
  identity \eqref{eq:TS-identity}; the factorization of $zK$ and the two weights
  in Lemma~\ref{lem:branch8}, including the derivative of the upper weight and the
  identity for $A-s/t-c(s/t)^2$; in Lemma~\ref{lem:branch9}, the slopes $w_S,w_B$,
  the equations for $w$ and $\log y$, the identity
  $(dw+e)L-(c-w)N=-(w-w_S)(w-w_B)$, the transformed system and the formula for
  $(F'/g_1)'$, and the comparison with Coppel's form; in
  Proposition~\ref{prop:nonpos-trace}, the potential $G$, the identities
  \eqref{eq:E-identities} and \eqref{eq:E1}, the derivative of
  $(z-h)g-2hG$, the formula for $(g_u(j)-g_u(i))/(j-i)$, and the scaling
  behaviour of $X$ and $Y$.
\item \emph{Section~\ref{sec:halforbits}.} The transport formulas of
  Lemma~\ref{lem:hl-det}, the endpoint formulas and the identity behind
  \eqref{eq:hl-gamma} in Lemma~\ref{lem:hl-endpoint}, formula \eqref{eq:hl-schw},
  the affine bounds and identities \eqref{eq:hl-Dstar} in the proof of
  Lemma~\ref{lem:hl-sign}, the solution of the linear system in
  \eqref{eq:hl-fit-transport}, the formula for $\mathcal T$ in \eqref{eq:hl-p},
  the invariance under the shift in Lemma~\ref{lem:hl-kr-local}, and the
  formula for $1-\Pi'$ used in Section~\ref{sec:standard}.
\item \emph{Section~\ref{sec:standard}.} The residues $A,B,C$; the formula for
  $\omega$ and $-\omega'/\omega$; the identity $R_{*,x}/V_x=-C\omega$ and the
  correction term in the case $B\ge C\theta^2$ of Theorem~\ref{thm:W1}; the
  formulas for $d$, $z_c$ and \eqref{eq:W1-R0}; the integral formulas for $H_0$
  and $H_0'$ and \eqref{eq:W1-T}; the expansion of $p_+$ for $A=0$; formulas
  \eqref{eq:W2-QV} and \eqref{eq:W2-TV}; the correction term in the case
  $B\ge C\theta^2$ of Theorem~\ref{thm:W2}; and the rational values in the remark
  on non-convexity.
\item \emph{Section~\ref{sec:cases}.} The coordinates on the saddle side and the
  relation $mw=sj$; the factorization $4kn=(2kz-m)^2-\delta$ and the root order;
  the weights in cases 3, 7, 11 and 12 and the identities $g=CW(z-z_f)$; the
  identity for $\beta+tg$ in case~4 and the derivative of $U$; the factorizations
  in case 11; the reflection formulas for the inner strip in case~12.
\item \emph{The case division.} The script enumerates the position of $d$
  relative to $0,S,B$ (seven possibilities), every order type of $(s,\eta,\xi,1)$
  with $s<1$ and $\eta<\xi$, including all equalities, and the three possible
  signs of $k$, $\delta$, $H_+$ and $T_B$. For each of the resulting $7371$
  combinations it evaluates the conditions of the twelve cases and verifies that
  exactly one of them holds. Some combinations are not realized by any system;
  this does not matter, since the check covers a superset of the actual
  parameter values.
\end{enumerate}

The command
\begin{verbatim}
python -B verify.py
\end{verbatim}
prints one line per group and stops with an error if any check fails. The checks
use Python assertions, so the script must not be run with the \texttt{-O}
option.

\section*{Acknowledgments}
We thank Claude (Anthropic) and GPT (OpenAI) for their assistance with this
work.


\begin{thebibliography}{99}

\bibitem{CCT}
C.~Cao, H.~Chen, Y.~Tang,
New criteria for upper bounds on the number of limit cycles in Li\'enard systems,
arXiv:2610.30417v2 [math.DS], 2026.

\bibitem{CGL}
B.~Coll, A.~Gasull, J.~Llibre,
Some theorems on the existence, uniqueness, and nonexistence of limit cycles
for quadratic systems,
\emph{J. Differential Equations} \textbf{67} (1987), 372--399.

\bibitem{Coppel88}
W.~A. Coppel,
Quadratic systems with a degenerate critical point,
\emph{Bull. Austral. Math. Soc.} \textbf{38} (1988), 1--10.

\bibitem{DP}
R.~J. Dickson, L.~M. Perko,
Bounded quadratic systems in the plane,
\emph{J. Differential Equations} \textbf{7} (1970), 251--273.

\bibitem{DHP}
F.~Dumortier, C.~Herssens, L.~Perko,
Local bifurcations and a survey of bounded quadratic systems,
\emph{J. Differential Equations} \textbf{165} (2000), 430--467.

\bibitem{LLZ}
C.~Li, J.~Llibre, Z.~Zhang,
Weak focus, limit cycles and bifurcations for bounded quadratic systems,
\emph{J. Differential Equations} \textbf{115} (1995), 193--223.

\bibitem{Perko}
L.~Perko,
\emph{Differential Equations and Dynamical Systems}, 3rd ed.,
Springer, New York, 2001.

\bibitem{Zhang58}
Zhang Zhifen,
On the uniqueness of limit cycles of certain equations of nonlinear oscillations,
\emph{Dokl. Akad. Nauk SSSR} \textbf{119} (1958), 659--662 (in Russian).

\bibitem{Zhang86}
Zhang Zhifen,
Proof of the uniqueness theorem of limit cycles of generalized Li\'enard equations,
\emph{Applicable Anal.} \textbf{23} (1986), 63--76.

\bibitem{ZZ}
Zhao Shenqi, Zhang Pingguang,
Uniqueness of limit cycle for the quadratic systems with weak saddle and focus,
\emph{Acta Math. Sin. (Engl. Ser.)} \textbf{20} (2004), 647--652.

\end{thebibliography}
\end{document}